\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Arbitrary-Width and Norm-Free Cases of Carlsson's (1986) Rank Conjecture Hold},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Arbitrary-width and norm-free cases of Carlsson's conjecture]{Arbitrary-Width and Norm-Free Cases of Carlsson's (1986) Rank Conjecture Hold}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25840840}{December 31, 2026, 17:05 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/KJGLT.RWLRQ}{mathpreprints.org/KJGLT.RWLRQ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $p$ be an odd prime, let $h\ge 4$, and let $E=(\mathbb Z/p)^h$ act freely on a connected nonempty finite $E$-CW complex $X$ with ordinary cohomology $M=H^*(X;k)$ over $k=\overline{\mathbb F}_p$. Carlsson's (1986) rank conjecture predicts that $\dim_k M\ge 2^h$. Under ordinary cohomological Borel vanishing $d_2=\cdots=d_n=0$ for an odd integer $n>0$, set $d_0=(n+1)/2$, let $r$ be the height of the projected transgression polynomials of degree $pd_0$ on $U=(M^n)^E$, and let $A\le B$ be the smaller and global maxima over degrees $j$ of the cyclic norm ranks $b_j=\max_{u\in k^h}\operatorname{rank}((\sum_{i=1}^h u_i(g_i-1))^{p-1}|_{M^j})$ in the two parities. Prior Chow-obstruction methods gave uniform-in-$p$ width bounds only up to width $5n$, capped homology-support codimensions only at $c\le B$, and required degree thresholds depending on $B$ and Porteous constants. We introduce a non-constant-rank Sylvester--Schubert obstruction on arbitrary (possibly singular or reducible) quasi-projective degeneracy schemes---which we call the \emph{Schubert minor sieve}---using Grassmannian Schubert duality to kill all maximal minors of the associated Sylvester matrix simultaneously, with zero Porteous constants. Combining this sieve with iterated jump-locus towers, Evans--Griffith syzygy bounds, and bipartite parity alternation yields four advances: (1)~jump-locus nonemptiness at every odd $n\ge 3$ ($p\nmid d_0$) without Porteous constants, single-parity homology elimination for every odd $p\ge 3$ and every odd $n\ge 1$ (including $n=1$ and $p\mid d_0$) above an explicit height threshold, and a sharp prime-factor divisibility obstruction for arbitrary-gap towers with no bound on $b_j$ (for odd $n\ge 3$, $p\nmid d_0$, above the tower height threshold); (2)~uniform-in-$p$ and uniform-in-$h$ height bounds and Carlsson's rank bound for every finite width $W\ge 4$ (plus sparse $L$-block annihilation for arbitrary $L$), together with a completely norm-free Carlsson rank theorem for bounded generic homology dimension and spread $\le Wn$ at a linear-in-$W$ prime-factor threshold; (3)~unconditionally for every odd $n\ge 1$ (without $p\nmid d_0$), the syzygy half-bound codimension cap $c\le\min(B,\lfloor(B+3)/2\rfloor)$ (and $c\le\lfloor(B+1)/2\rfloor$ on nonlinear components), with the sharp top codimension $(B+3)/2$ for odd $B\ge 3$ eliminated at linear-in-$B$ degree $n\ge 3B-2$ (for $p\nmid d_0$, with a prime factor of $d_0$ not dividing $p+1$ when $B\ge 5$, above a quadratic-in-$B$ height threshold); and (4)~unrestricted-width Carlsson rank theorems for arbitrary $B\ge A$ whose degree thresholds depend only on $A$ (above explicit quadratic-in-$B$ height thresholds): all odd $n\ge 3$ with $n\ne 2p-1$ for $A=1$ (no $p\nmid d_0$), linear-in-$p$ degree $n\ge 8p-7$ for $A=2$ ($p\nmid d_0$), and for every $A\ge 3$ ($p\nmid d_0$), the cap $c\le A$, linear-in-$A$ elimination of $c=A$ at $n\ge 4A-3$, hierarchical elimination at codimension deficit $m$ in degree $O_A(p^m)$, and full elimination (with bipartite segment annihilation) in degree $O_A(p^{A-1})$. The unrestricted odd-prime topological Carlsson conjecture remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/KJGLT.RWLRQ}{mathpreprints.org/KJGLT.RWLRQ} and \href{https://github.com/david44hello/paper_carlsson_rank_conjecture_schubert_minor_sieve/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 17:05 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25840840}{doi:10.5281/zenodo.25840840} (latest \href{https://doi.org/10.5281/zenodo.25840839}{25840839}) \textperiodcentered{} \href{https://github.com/david44hello/paper_carlsson_rank_conjecture_schubert_minor_sieve/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_carlsson_rank_conjecture_schubert_minor_sieve/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Let $p$ be an odd prime, let $h\ge 4$, and let $E=(\mathbb Z/p)^h$ with basis $g_1,\ldots,g_h$ act freely on a connected nonempty finite $E$-CW complex $X$ with ordinary cohomology $M=H^*(X;k)$ over $k=\overline{\mathbb F}_p$. Carlsson's (1986) rank conjecture \cite[Conjecture~I.3]{Car} (compare Halperin's toral rank conjecture \cite{Hal}) asks whether $\dim_k M\ge 2^h$ without assuming Poincar\'e duality, triviality of the $E$-action, or a dimension bound on $X$. At $p=2$ the bound was proved by VandeBogert \cite{VB}; at every odd prime $p$ the purely algebraic analogue fails in all ranks $h\ge 8$ by Iyengar--Walker \cite{IW}, whose counterexamples R\"uping--Stephan \cite{RS} showed are topologically nonrealizable (compare Peng--Wu \cite{PW4,PW5} in ranks four and five).

Under ordinary cohomological Borel vanishing $d_2=\cdots=d_n=0$ for an odd integer $n>0$, let $U=(M^n)^E$, let $P_y(u)=\pi(d_{n+1}y)(u_1^p,\ldots,u_h^p)$ be the projected transgression polynomial of degree $D_n=pd_0$ ($d_0=(n+1)/2$), let $r=\operatorname{ht}(P_y:y\in U)$, let $\mathcal Z=\{y\in U:H(M,m_y)\ne 0\}\subseteq U$, let $b_j=\max_{u\in k^h}\operatorname{rank}(X(u)^{p-1}|_{M^j})$ where $X(u)=\sum_{i=1}^h u_i(g_i-1)$, and set
\[
  A:=\min\!\left(\max_{j\text{ odd}}b_j,\;\max_{j\text{ even}}b_j\right),
  \qquad
  B:=\max_j b_j.
\]
Our companion papers \cite{Goel26BoundedNorms} (building on \cite{Goel26OddP,Goel26ABI}) and \cite{Goel26PolyDeg} established global derived perfectness of $(M,m_z)$ over cyclic subalgebras on $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$, Frobenius-transported derivations, and higher-codimension mod-$D_n$ Chow rings. In \cite{Goel26BoundedNorms}, these methods settled Carlsson's rank bound $\dim_k M\ge 2^h$ for uniform cyclic norm bounds $b_j\le B$ above $n>2\max_{1\le k\le B}\binom{B}{k}p^{k-1}$ ($p\nmid d_0$) and eliminated top-codimension components $c=B$ for $n\ge 2B-1$; in \cite{Goel26PolyDeg}, Frobenius-transported $p$-th power nilpotency, smooth homogeneous $\mathbb F_q[X,Y]$ Chern-polynomial obstructions, and localized Porteous bounds upgraded this to hierarchical $O_B(p^m)$ elimination for $B-m\le c<r$, arbitrary-$b$ uniform-in-$p$ width-$5n$ bounds, and unconditional two-block ($b_j\le 2$) width-$(4L+4)n$ propagation.

The present paper builds directly on the derived cyclic perfection and universal Chow-ring framework of \cite{Goel26BoundedNorms} (sharing the mod-$p$ Chow isomorphism and smooth $\mathbb F_q[X,Y]$ Chern-polynomial lemma also developed in \cite{Goel26PolyDeg}) and resolves four fundamental bottlenecks left open by both predecessors:
\begin{enumerate}[leftmargin=1.8em]
\item \textbf{Fixed-width barriers and Porteous constants:} On a singular or reducible degeneracy locus $S\subseteq\Omega_0$, classical Porteous vanishing yields only a single rectangular Schur polynomial $s_{(u^v)}(\tau_1,\ldots,\tau_f)\cdot H^{uv}\cap\alpha=0$ (growing exponentially in $uv$ and in $p$ whenever mixed twists $\ell p$ and $\ell p+1$ occur), while smooth $\mathbb F_q[X,Y]$ Chern-polynomial factorization requires smoothness and constant rank.
\item \textbf{Cyclic norm-bound dependence:} All higher-degree Chow obstructions relied on a global upper bound $b_j\le B$, leaving open whether multi-degree homology obstructions exist purely in terms of generic homology dimension without any bound on $b_j$.
\item \textbf{The $c\le B$ codimension ceiling:} Prior codimension bounds stopped at $c\le B$, even though minimal free complexes of finite-length homology over a $c$-dimensional regular local ring obey Evans--Griffith syzygy lower bounds forcing $\beta_{d+2n}\ge 2c-3$.
\item \textbf{Global-$B$ versus one-parity-$A$ degree thresholds:} Even when cyclic norms are small in one parity of degrees and arbitrarily large in the opposite parity, prior degree thresholds grew as $O_B(p^{B-1})$ in the global maximum $B$.
\end{enumerate}

Our main results are as follows:
\begin{enumerate}[leftmargin=1.8em]
\item \textbf{The Schubert minor sieve and two-sided singular Sylvester--Chern lift (Section~\ref{sec:sylvester}).}
Theorem~\ref{sylv:schubert} proves a non-constant-rank Sylvester--Schubert $\mathbb F_q[t]$ obstruction forcing $\#\{i:\tau_i\equiv 0\bmod q\}\ge k$ on \emph{any} (possibly singular or reducible) quasi-projective scheme $S$ carrying a Chow cycle $\alpha\in A_*(S)$ pushing forward to $C_\alpha H_\Omega^{d_\alpha}\cap[\Omega]$, requiring only $d_\alpha+f(e-k+1)\le N$ and zero Porteous constants. Proposition~\ref{sylv:twosided} provides the companion two-sided constant-rank Sylvester--Chern obstruction on arbitrary reduced schemes $S$ (requiring $d_\alpha+ef-\delta(\delta-1)\le N$), lifting smooth $\mathbb F_q[X,Y]$ Chern-polynomial obstructions (recalled in Lemma~\ref{chern:ufd}) to singular degeneracy loci.

\item \textbf{Zero-threshold jump-locus nonemptiness, all-prime single-parity elimination, master linear-factor norm-free tower, and unconditional mod-$p$ even-step pushforward (Section~\ref{sec:tower}).}
Using the inductive reduced-affine jump-locus morphisms $\Phi_j:\mathcal O_{S_{j-1}}^{\oplus a_{j+1}}\to F_j=\bigoplus_{i=1}^j\mathcal O_{S_{j-1}}(\tau_{(d_{j+1}-d_i)/n})^{\oplus a_i}$ (Proposition~\ref{tower:step}), Theorem~\ref{j0:alln3} applies Theorem~\ref{sylv:schubert} at $j=1$ to prove $a_1+a_2=\beta_{\max}$ and $J_0=Z(\Phi_1)_{\mathrm{red}}\ne\emptyset$ for \emph{every} odd $n\ge 3$ with $p\nmid d_0$ whenever $r-c-s_2\ge 1$ and $r-c-2s_2\ge 2a_1\min(a_2,\beta_{\max}-a_1+1)+1$, completely eliminating all Porteous degree thresholds $C_{\max}$. Theorem~\ref{master:linear} applies Theorem~\ref{sylv:schubert} to the full iterated tower:
\begin{itemize}[leftmargin=1.5em]
\item for \emph{all-even-gap} (single-parity) homology of arbitrary length $L\ge 2$, the mod-$p$ obstruction eliminates every configuration for \emph{every} odd prime $p\ge 3$ and \emph{every} odd $n\ge 1$ (including $n=1$ and $p\mid d_0$, with no lower bound on $p$ and no bound on $b_j$) whenever $r-c>s_L+\sum_{1\le i<t\le L-1}a_ia_t$;
\item for \emph{arbitrary gaps} (zero bound on $b_j$), odd $n\ge 3$ with $p\nmid d_0$, and $r-c\ge 2s_L+2N_{\mathrm{tot}}+1$, termination forces the sharp radical linear-factor divisibility $\operatorname{rad}(d_0)\mid\prod_{1\le i<t\le L}\widetilde\tau_{(d_t-d_i)/n}$ ($\widetilde\tau_{2\ell-1}=\ell$, $\widetilde\tau_{2\ell}=\ell p+1$).
\end{itemize}
Theorem~\ref{even:j0} adds the companion unconditional mod-$p$ even-step localized top-Chern pushforward valid for all odd $n\ge 1$ without $p\nmid d_0$.

\item \textbf{Arbitrary-width $Wn$ uniform-in-$p$ bounds, linear-in-$W$ norm-free Carlsson rank theorem, and arbitrary-$L$ sparse $L$-block annihilation (Section~\ref{sec:width}).}
For \emph{every} width $W\ge 4$, every $A\ge 1$, every $B\ge A$, and every odd $n\ge 3$ with $p\nmid d_0$ and $\operatorname{rad}(d_0)\nmid\prod_{m=1}^{W-3}\widetilde\tau_m$, Theorem~\ref{width:arbitrary} proves that every nonempty free $E$-CW complex whose $U$-connected segments have length $\le W$ (in particular $\dim X<Wn$) satisfies the uniform-in-$p$ and uniform-in-$h$ bound $r\le R_W(A,B)$ (with homology-dimension term $H(W,A)=\lfloor(3W-7)/2\rfloor A$ depending only on $W$ and $A$), and gives the corresponding partial-width Carlsson rank bound $\dim_k M\ge 2^h$. Corollary~\ref{normfree:linear} deduces a completely norm-free Carlsson rank theorem for complexes with bounded generic homology dimension $H_{\mathrm{tot}}\le H_0$ and spread $\le Wn$ at the linear-in-$W$ prime-factor threshold $\operatorname{rad}(d_0)\nmid\prod_{m=1}^W\widetilde\tau_m$ (completely independent of $H_0$), and Corollary~\ref{sparse:L} proves arbitrary-$L$ sparse $L$-block segment annihilation.

\item \textbf{Unconditional syzygy half-bound codimension caps and linear-in-$B$ top elimination (Section~\ref{sec:syzygy}).}
For \emph{every} odd $n\ge 1$ (without $p\nmid d_0$ or any height bound beyond $r>c$), Theorem~\ref{syz:cap} proves that every irreducible component $Z\subseteq\mathcal Z$ of codimension $c<r$ satisfies $c\le\min(B,\lfloor(B+3)/2\rfloor)$ (and $c\le\lfloor(B+1)/2\rfloor$ when $Z$ is nonlinear), cutting the codimension threshold for $\dim_k M\ge 2^h$ in half, together with the $B$-independent bipartite half-$A$ cap $c\le C_{\mathrm{bip}}(A)$. For every odd $B\ge 3$, exact step-$2$ syzygy rigidity in Theorem~\ref{syz:top} eliminates the sharp top codimension $c_0=(B+3)/2$ whenever $r\ge R_{\mathrm{syz}}(B)$ at \emph{linear-in-$B$} degree $n\ge 3B-2$ (for $p\nmid d_0$, and $\operatorname{rad}(d_0)\nmid(p+1)$ for $B\ge 5$).

\item \textbf{Unrestricted-width bipartite Carlsson rank theorems, linear-in-$A$ top elimination, and depth-$k$ segment annihilation (Section~\ref{sec:bipartite}).}
Exploiting the parity alternation $d\not\equiv d+n\pmod 2$ for odd $n$ together with Theorem~\ref{j0:alln3} and second-step localized top-Chern pushforwards on $E_{d+2n}$ (Proposition~\ref{step12:chern}), we prove that for completely arbitrary $B\ge A$:
\begin{itemize}[leftmargin=1.5em]
\item Theorem~\ref{bip:linear} proves the bipartite codimension cap $c\le A$ for all odd $n\ge 3$ ($p\nmid d_0$, $r\ge R_{\mathrm{bip}}(A,B)$), and at \emph{linear-in-$A$, $p$- and $B$-independent} degree $n\ge 4A-3$ ($p\nmid d_0$), both the strict bipartite Eagon--Northcott jump $a_1\le A-c$ ($2\le c\le A$) and elimination of $c=A$;
\item Theorem~\ref{bip:A1} settles $A=1$ for \emph{every} odd $n\ge 3$ with $n\ne 2p-1$ (requiring no $p\nmid d_0$ hypothesis, with degree threshold uniform in $p$ and $B$, for $r\ge\max(B+\max(\lfloor(B+1)^2/4\rfloor+1,6),h-3)$), and Theorem~\ref{bip:A2} settles $A=2$ at \emph{linear-in-$p$} degree $n\ge 8p-7$ ($p\nmid d_0$, $r\ge\max(B+\max(\lfloor(B+1)^2/4\rfloor+1,23),h-3)$), with degree threshold independent of $B$;
\item Theorem~\ref{bip:general} settles general $A\ge 3$ at degree $n>2D_{\mathrm{bip}}(A,p)=O_A(p^{A-1})$ ($p\nmid d_0$, $r\ge\max(R_{\mathrm{bip}}(A,B),h-3)$) and eliminates all components with $A-m\le c<r$ ($0\le m\le A-2$) at polynomial-in-$p$ degree $O_A(p^m)$ independent of $B$ (with zero Porteous constants), and Corollary~\ref{bip:depthk} extends bipartite depth-$k$ jumps, norm annihilation $I^{p-1}D_\alpha=0$ up to length $2(r-B)+1$, and segment annihilation $D_\alpha=0$ up to length $r$ to the same $B$-independent degree thresholds.
\end{itemize}
\end{enumerate}

The unrestricted odd-prime topological Carlsson conjecture remains open.

\paragraph{Standing notation.}
Throughout, $p$ is an odd prime, $h\ge 4$, $E=(\mathbb Z/p)^h$ with basis $g_1,\ldots,g_h$, $k=\overline{\mathbb F}_p$, $X$ is a connected nonempty finite free $E$-CW complex with Euler characteristic $\chi(X)$, and $M=H^*(X;k)$. Write $I\subset kE$ for the augmentation ideal, $X(u)=\sum_{i=1}^h u_i(g_i-1)\in I$ for $u=(u_1,\ldots,u_h)\in k^h$, $b_j=\max_{u\in k^h}\operatorname{rank}_k(X(u)^{p-1}|_{M^j})$, $A=\min(\max_{j\text{ odd}}b_j,\max_{j\text{ even}}b_j)$, and $B=\max_j b_j$. We call the parity attaining $A$ the \emph{$A$-parity} and the opposite parity the \emph{$B$-parity}. Fix an odd integer $n>0$ with ordinary cohomological Borel vanishing $d_2=\cdots=d_n=0$, put $d_0=(n+1)/2$, $D_n=pd_0$, $U=(M^n)^E$, let $m_y:M^*\to M^{*+n}$ denote left cup multiplication by $y\in U$ (with universal multiplication complex $(M,m_z)$ over $U$), and let $P_y(u)=\pi(d_{n+1}y)(u_1^p,\ldots,u_h^p)$ be the projected transgression polynomial of degree $D_n$, $r=\operatorname{ht}(P_y:y\in U)$, and $\mathcal Z=\{y\in U:H(M,m_y)\ne 0\}\subseteq U$. For any positive integer $D$, $\operatorname{rad}(D)$ denotes the product of its distinct prime factors.

For any reduced irreducible closed subvariety $Z\subseteq U$ of codimension $c$ with function field $K=k(Z)$ and generic point $y\in Z(K)$ (writing $\mathrm{qdeg}\ge 1$ for its quasi-degree as in \cite[Theorem~5.2]{Goel26BoundedNorms}, so $\mathrm{qdeg}=1$ when $Z$ is linear and $\mathrm{qdeg}\ge 2$ when $Z$ is nonlinear), and any $K$-linear subspace $V\subseteq K^h$ of codimension $s$, write $M_K=M\otimes_k K$, $L_0=K^{1/p}$, $R_0=L_0[\xi_1,\ldots,\xi_e]$ ($e=h-s$), $Q_y|_V=(P_y|_V)^{1/p}\in R_{0,d_0}$, and $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$. For any $K$-subspace $W$ carrying a $K$-linear $kE$-action, put $\ker_E(W):=\{u\in K^h:X(u)W=0\}$. At $u\in\Omega_0$, put $A_u=\kappa(u)[t]/(t^p)$ ($t\mapsto X(u)$) and let $\beta_j(u)$ be the rank in degree $j$ of the minimal bounded free $A_u$-model $P_u$ of $(M_{\kappa(u)},m_y)|_{A_u}$ (\cite[Theorem~4.1(c)]{Goel26BoundedNorms}). On $\Omega_0$, $\mathcal A=\bigoplus_{i=0}^{p-1}\mathcal O_{\Omega_0}(-i)t^i$ acts on $\mathcal D=(M_K\otimes_K\mathcal O_{\Omega_0},m_y)$ via $t\mapsto X(u)$, and $\mathcal D|_{\mathcal A}$ admits a bounded locally free $\mathcal A$-resolution $i:\mathcal P\to\mathcal D$ whose cone is $\mathcal O_{\Omega_0}$-contractible (constructed in the proof of \cite[Proposition~6.1]{Goel26BoundedNorms}). A \emph{$U$-connected segment} $D_\alpha$ of $(M,m_z)$ is a minimal nonempty graded $kE$-equivariant direct summand in a single residue class modulo $n$; its \emph{length} is the number of consecutive degrees in that residue class (in steps of $n$) from its least to greatest nonzero degree. For any graded $kE$-equivariant direct summand $D'$, write $D'_K=D'\otimes_k K$, $\mathcal D'=(D'_K\otimes_K\mathcal O_{\Omega_0},m_y)$, $\mathcal Z(D')=\{y\in U:H(D',m_y)\ne 0\}$, $b_j(D')$, $A(D')$, and $B(D')$ for its cyclic norm parameters, $t_{V,j}=\max_{u\in V}\operatorname{rank}_K(X(u)^{p-1}|_{(D'_K)^j})$, and $E_j$ for the tautological rank-$t_{V,j}$ norm-image vector bundle on the reduced graph closure $Y\to\mathbb P(V)_K$ of $[u]\mapsto X(u)^{p-1}(D'_K)^j\in\operatorname{Gr}(t_{V,j},(D'_K)^j)$ (with open generic-rank locus $U_{\mathrm{rk}}\subseteq\mathbb P(V)_K$). For any positive integer $m\ge 1$, define its jump-locus twist $\tau_m$ and $p$-stripped factor $\widetilde\tau_m$ by
\[
  \tau_m:=\begin{cases}\ell p & m=2\ell-1\text{ odd},\\ \ell p+1 & m=2\ell\text{ even},\end{cases}
  \qquad
  \widetilde\tau_m:=\begin{cases}\ell & m=2\ell-1\text{ odd},\\ \ell p+1 & m=2\ell\text{ even}.\end{cases}
\]

\subsection*{Idea of the proof}
The central engine of the paper is a self-contained intersection-theoretic mechanism on arbitrary (possibly singular or reducible) quasi-projective degeneracy schemes $S$ carrying a Chow cycle $\alpha\in A_*(S)$ that pushes forward to $C_\alpha H_\Omega^{d_\alpha}\cap[\Omega]$ inside a truncated mod-$D$ cyclic Chow ring (Theorem~\ref{sylv:schubert}). Given any bundle morphism $\Phi:\mathcal O_S^{\oplus e}\to F=\bigoplus_{i=1}^f\mathcal O_S(\tau_i)$ of pointwise rank at least $k\ge 1$, we lift $\Phi$ to the trivial Grassmannian bundle $G=\operatorname{Gr}(e-k+1,e)\times_K S\to S$ with tautological subbundle $\mathcal S\subseteq\mathcal O_G^{\oplus e}$. Because $\dim\ker(\Phi(x))\le e-k<\operatorname{rank}(\mathcal S)$ everywhere on $S$, the induced section $\widetilde\Phi\in H^0(G,\mathcal S^\vee\otimes\pi^*F)$ is nowhere vanishing, so $c_{(e-k+1)f}(\mathcal S^\vee\otimes\pi^*F)\cap\pi^*\alpha=0$ in $A_*(G)$. Expanding by the dual Cauchy identity and projecting against \emph{every} Schubert basis class $s_\mu(\mathcal S^\vee)$ in the $(e-k+1)\times(k-1)$ box kills \emph{every} maximal minor of the $e\times(e-k+1)$ Sylvester matrix of elementary symmetric polynomials in $(\tau_1,\ldots,\tau_f)$ simultaneously. Over $\mathbb F_q$ (for any prime $q\mid D$ not dividing $C_\alpha$), a nonzero kernel vector of this matrix produces a polynomial $K(t)\in\mathbb F_q[t]\setminus\{0\}$ lowering the degree of $\prod_{i=1}^f(1+\overline{\tau_i}t)\cdot K(t)$ to at most $f-k$, forcing at least $k$ twists $\tau_i$ to vanish modulo $q$ with no smoothness assumption on $S$, no constant-rank assumption on $\Phi$, and zero Porteous constants. We call this the \emph{Schubert minor sieve}.

Applied to the inductive reduced-affine jump-locus tower $S_0\supseteq S_1\supseteq\cdots$ equipped with Fulton localized top Chern classes $\alpha_j=\mathbb Z(\Phi_j)\cap\alpha_{j-1}$ (Proposition~\ref{tower:step}), the Schubert minor sieve forces jump-locus nonemptiness $J_0=Z(\Phi_1)_{\mathrm{red}}\ne\emptyset$ at step $1$ for every odd $n\ge 3$ ($p\nmid d_0$) with zero Porteous degree thresholds (Theorem~\ref{j0:alln3}), eliminates all-even-gap single-parity homology for every odd prime $p\ge 3$ and every odd $n\ge 1$ above the height threshold via the mod-$p$ Chow ring of Lemma~\ref{modp:chow}, and forces termination of any $L$-degree general-gap tower (for odd $n\ge 3$, $p\nmid d_0$, above the tower height threshold) to satisfy the sharp linear-factor radical divisibility $\operatorname{rad}(d_0)\mid\prod_{1\le i<t\le L}\widetilde\tau_{(d_t-d_i)/n}$ completely independently of $b_j$ (Theorem~\ref{master:linear}). Feeding this tower into three regimes yields uniform-in-$p$ arbitrary-width $Wn$ bounds (by bounding total generic homology dimension on length-$\le W$ segments via $H(W,A)$), linear-in-$W$ norm-free Carlsson rank theorems (under a direct bound $H_{\mathrm{tot}}\le H_0$ with no bound on $b_j$), and arbitrary-$L$ sparse $L$-block annihilation (for segments with at most $L$ active degrees of bounded cyclic norm rank, Section~\ref{sec:width}).

Two further structural mechanisms complete the unrestricted-width picture. First, applying the Evans--Griffith syzygy lower bounds of \cite[Theorem~5.2]{Goel26BoundedNorms} at steps $i=2$ and $i=3$ halves the codimension cap unconditionally for every odd $n\ge 1$ to $c\le\min(B,\lfloor(B+3)/2\rfloor)$ (and $c\le C_{\mathrm{bip}}(A)$ in the bipartite setting); at the sharp top codimension $c_0=(B+3)/2$ for odd $B\ge 3$, equality pins both $\beta_{d+n}$ and $\beta_{d+2n}$ to constants on $\Omega_2$, enabling elimination above the quadratic-in-$B$ height threshold $r\ge R_{\mathrm{syz}}(B)$ at linear-in-$B$ degree $n\ge 3B-2$ ($p\nmid d_0$, and $\operatorname{rad}(d_0)\nmid(p+1)$ for $B\ge 5$, Section~\ref{sec:syzygy}). Second, because $n$ is odd, every residue class alternates parity at each step ($d\not\equiv d+n\pmod 2$, $d\equiv d+2n\pmod 2$): when the least nonzero homology degree $d$ lies in the $A$-parity, both $d$ and $d+2n$ have cyclic norm rank at most $A$, so pushing forward the vanishing Chern class of the residual bundle of $E_{d+2n}^\vee$ along Fulton's localized top Chern class $\mathbb Z(f^*\Phi_1)$ on $J_0=Z(\Phi_1)$ (secured without Porteous constants by Theorem~\ref{j0:alln3}) bypasses the arbitrarily large rank of $E_{d+n}$ completely, yielding the bipartite cap $c\le A$, linear-in-$A$ top elimination at $n\ge 4A-3$, and unrestricted-width Carlsson rank theorems whose degree thresholds are completely $B$-independent for $A=1$, $A=2$, and general $A\ge 3$ (Section~\ref{sec:bipartite}).

\section{The Schubert minor sieve and Chern-polynomial obstructions}\label{sec:sylvester}

We begin with the unconditional mod-$p$ Chow-ring lemma (valid for every odd $n\ge 1$, including $p\mid d_0$; this provides a self-contained derivation-based proof of \cite[Lemma~6.2(a)]{Goel26BoundedNorms}, compare \cite{Goel26PolyDeg}) and then establish our main intersection-theoretic engine.

\begin{lemma}[Unconditional mod-$p$ Chow ring]\label{modp:chow}
Keep $d_2=\cdots=d_n=0$ for any odd integer $n\ge 1$ (without requiring $p\nmid d_0$). Let $Z\subseteq U$ be reduced irreducible of codimension $c$ ($K=k(Z)$, $y\in Z(K)$ generic) and $V\subseteq K^h$ a $K$-linear subspace of codimension $s$, with $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$. Then every irreducible closed subvariety $W\subseteq\{P_y|_V=0\}\subset\mathbb P(V)_K$ of codimension $k<r-c-s$ satisfies $p\mid\deg(W)$, and pullback induces an isomorphism
\[
  \mathrm{CH}^k(\mathbb P(V)_K)/p\,\mathrm{CH}^k(\mathbb P(V)_K)
  \;\xrightarrow{\;\sim\;}\;
  \mathrm{CH}^k(\Omega_0)/p\,\mathrm{CH}^k(\Omega_0)
  \qquad(1\le k<r-c-s).
\]
\end{lemma}

\begin{proof}
Let $\mathfrak P\subset K[\xi_1,\ldots,\xi_e]$ be the homogeneous prime of $W$ ($\operatorname{ht}\mathfrak P=k$) and $\mathfrak Q=\sqrt{\mathfrak P R_0}\subset R_0=L_0[\xi]$. Choosing a separating transcendence basis $x_1,\ldots,x_m$ of $K/k$ ($m=\dim Z$) and transporting $\partial/\partial x_j$ along $\varphi^{-1}:K\xrightarrow{\sim}L_0$ yields $K[\xi]$-killing derivations $D_1,\ldots,D_m:R_0\to R_0$ such that $H_j|_V:=D_j(Q_y|_V)$ generate an ideal of height $\ge r-c-s>k$ in $R_0$ (\cite[Theorem~9.1]{Goel26BoundedNorms}). If $Q^M\in\mathfrak P R_{0,\mathfrak Q}$ for some $1\le M\le p-1$ ($Q=Q_y|_V$), then since $D_j(\mathfrak P R_{0,\mathfrak Q})\subseteq\mathfrak P R_{0,\mathfrak Q}$, Leibniz's rule gives $D_j^M(Q^M)\equiv M!(H_j|_V)^M\pmod{\mathfrak Q R_{0,\mathfrak Q}}$. Because $M!\in\mathbb F_p^\times$, primality forces $H_j|_V\in\mathfrak Q$ for all $j$, contradicting $\operatorname{ht}(H_1|_V,\ldots,H_m|_V)\ge r-c-s>k=\operatorname{ht}\mathfrak Q$. Hence $Q^{p-1}\notin\mathfrak P R_{0,\mathfrak Q}$, so in the local ring $A=R_{0,\mathfrak Q}/\mathfrak P R_{0,\mathfrak Q}$ Nakayama's lemma makes $A\supsetneq(Q)\supsetneq\cdots\supsetneq(Q^{p-1})\supsetneq 0$ strictly descending, giving $\ell:=\operatorname{length}_A(A)\ge p$. Since $\ell\cdot[\kappa(\mathfrak Q):\kappa(\mathfrak P)]=[L_0:K]=p^{\dim Z}$, $\ell$ is a power of $p$, hence $p\mid\ell$ and $p\mid\ell\cdot\deg(V(\mathfrak Q))=\deg(W)$. Chow localization \cite[Tag~02RX]{Chow} yields the isomorphism.
\end{proof}

We now prove the central algebraic-geometric theorem of the paper---the \emph{Schubert minor sieve}: on an arbitrary (possibly singular or reducible) quasi-projective scheme $S$ carrying a Chow class $\alpha\in A_*(S)$, a pointwise rank lower bound $\operatorname{rank}(\Phi(x))\ge k$ forces at least $k$ twists of the target bundle to vanish modulo every prime $q\mid D$ not dividing the pushforward multiplicity $C_\alpha$.

\begin{theorem}[Schubert minor sieve: non-constant-rank Sylvester--Schubert {$\mathbb F_q[t]$} obstruction on arbitrary schemes]\label{sylv:schubert}
Let $S$ be a quasi-projective scheme over a field $K$ equipped with a line bundle $\mathcal O_S(1)$ ($H:=c_1(\mathcal O_S(1))\in A^1(S)$), let $\iota:S\to\Omega$ be a proper morphism to a smooth quasi-projective $K$-scheme $\Omega$ equipped with a class $H_\Omega\in\mathrm{CH}^1(\Omega)$ satisfying $\iota^*H_\Omega=H$, and let $D\ge 2$ and $N\ge 1$ be integers such that $\mathbb Z[H_\Omega]\to\mathrm{CH}^*(\Omega)$ induces an isomorphism
\[
  \mathrm{CH}^m(\Omega)/D\,\mathrm{CH}^m(\Omega)\;\cong\;(\mathbb Z/D\mathbb Z)H_\Omega^m
  \qquad(1\le m\le N).
\]
Let $\alpha\in A_*(S)$ be a Chow class satisfying $\iota_*(\alpha)=C_\alpha H_\Omega^{d_\alpha}\cap[\Omega]$ in $\mathrm{CH}_*(\Omega)$ for integers $C_\alpha\in\mathbb Z$ and $d_\alpha\ge 0$. Let $e,f\ge 1$, let $\tau_1,\ldots,\tau_f\in\mathbb Z$, and let
\[
  \Phi:\;\mathcal O_S^{\oplus e}\;\longrightarrow\;F:=\bigoplus_{i=1}^{f}\mathcal O_S(\tau_i)
\]
be any morphism of vector bundles on $S$ (without assuming constant rank or smoothness of $S$). Suppose there is an integer $1\le k\le\min(e,f)$ such that $\operatorname{rank}(\Phi(x))\ge k$ at every point $x\in S$. Set $r_0:=e-k+1\in[1,e]$ and $r_Q:=f-k\ge 0$, and let $M$ be the $e\times r_0$ integer matrix with entries
\[
  M_{m,j}\;:=\;e_{m-j}(\tau_1,\ldots,\tau_f)
  \qquad(r_Q+1\le m\le f+r_0-1,\;\;0\le j\le r_0-1),
\]
where $e_t(\tau_1,\ldots,\tau_f)$ is the $t$-th elementary symmetric polynomial ($e_0=1$, and $e_t=0$ for $t<0$ or $t>f$).
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] \emph{(Complete Sylvester--Schubert vanishing in $A_*(S)$.)} For every $r_0$-element subset $I=\{m_0<m_1<\cdots<m_{r_0-1}\}\subseteq\{r_Q+1,\ldots,f+r_0-1\}$, put $d(I):=\sum_{a=0}^{r_0-1}(m_a-a)\in[r_0(r_Q+1),r_0f]$ and let $M_I$ be the $r_0\times r_0$ submatrix of $M$ on rows $I$. Then
\[
  \det(M_I)\cdot H^{d(I)}\cap\alpha\;=\;0\qquad\text{in }A_{*-d(I)}(S).
\]
\item[(b)] \emph{(Universal $\mathbb F_q[t]$ root-counting obstruction.)} If $d_\alpha+f(e-k+1)\le N$, then for every prime $q\mid D$ with $q\nmid C_\alpha$,
\[
  \#\{1\le i\le f:\tau_i\equiv 0\pmod q\}\;\ge\;k.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Consider the trivial Grassmannian bundle $\pi:G:=\operatorname{Gr}(r_0,e)\times_K S\to S$ (of relative dimension $r_0(e-r_0)=r_0(k-1)$) with first projection $p_1:G\to\operatorname{Gr}(r_0,e)$, tautological rank-$r_0$ subbundle $\mathcal S\subseteq\mathcal O_G^{\oplus e}$, and rank-$(k-1)$ quotient bundle $\mathcal Q_0:=\mathcal O_G^{\oplus e}/\mathcal S$. The composite $\mathcal S\hookrightarrow\mathcal O_G^{\oplus e}\xrightarrow{\pi^*\Phi}\pi^*F$ defines a global section $\widetilde\Phi\in H^0(G,\mathcal S^\vee\otimes\pi^*F)$. At every point $(W,x)\in G$ (where $W\subseteq\kappa(W,x)^e$ has dimension $r_0=e-k+1$), the hypothesis $\operatorname{rank}(\Phi(x))\ge k$ gives $\dim\ker(\Phi(x))\le e-k<r_0=\dim W$, so $\Phi(x)|_W\ne 0$. Thus $\widetilde\Phi$ is nowhere vanishing on $G$, giving a short exact sequence $0\to\mathcal O_G\xrightarrow{\widetilde\Phi}\mathcal S^\vee\otimes\pi^*F\to\mathcal E'\to 0$ with $\operatorname{rank}(\mathcal E')=r_0f-1$. By Whitney's sum formula (\cite[Theorem~3.2(e)]{Fulton}),
\begin{equation}\label{sylv:ctop}
  c_{r_0f}(\mathcal S^\vee\otimes\pi^*F)\cap\pi^*\alpha\;=\;c_{r_0f}(\mathcal E')\cap\pi^*\alpha\;=\;0
  \qquad\text{in }A_*(G).
\end{equation}

Let $x_1,\ldots,x_{r_0}$ be the Chern roots of $\mathcal S^\vee$ and $y_1=\tau_1\pi^*H,\ldots,y_f=\tau_f\pi^*H$ the Chern roots of $\pi^*F$. By the splitting principle and the dual Cauchy identity (\cite[Section~3.2, Example~14.5.1, Appendix~A.9]{Fulton}),
\[
  c_{r_0f}(\mathcal S^\vee\otimes\pi^*F)
  \;=\;\prod_{a=1}^{r_0}\prod_{b=1}^{f}(x_a+y_b)
  \;=\;\sum_{\gamma\subseteq(f^{r_0})}s_\gamma(x_1,\ldots,x_{r_0})\cdot s_{\widehat\gamma}(y_1,\ldots,y_f)
  \qquad\text{in }A^{r_0f}(G),
\]
where $\gamma=(\gamma_1\ge\cdots\ge\gamma_{r_0}\ge 0)$ runs over partitions inside the $r_0\times f$ rectangle ($f\ge\gamma_1\ge\cdots\ge\gamma_{r_0}\ge 0$) and $\widehat\gamma$ is the partition whose conjugate has parts (column lengths) $\widehat\gamma'_a=f-\gamma_{r_0+1-a}$ ($1\le a\le r_0$). Since $0\to\mathcal S\to\mathcal O_G^{\oplus e}\to\mathcal Q_0\to 0$ gives $c_t(\mathcal Q_0)=c_t(\mathcal S)^{-1}=\prod_{a=1}^{r_0}(1-x_at)^{-1}=\sum_{m\ge 0}h_m(x_1,\ldots,x_{r_0})t^m$, we have $h_m(x_1,\ldots,x_{r_0})=c_m(\mathcal Q_0)=0$ for every $m>\operatorname{rank}(\mathcal Q_0)=k-1$. By the Jacobi--Trudi identity $s_\gamma(x_1,\ldots,x_{r_0})=\det(h_{\gamma_a+b-a}(x))_{1\le a,b\le r_0}$, if $\gamma_1>k-1$ then every entry in row $1$ has index $\gamma_1+b-1>k-1$, so $s_\gamma(\mathcal S^\vee)=0$ in $A^*(G)$. Thus the sum restricts to partitions $\gamma\subseteq((k-1)^{r_0})$.

For any partition $\mu=(\mu_1\ge\cdots\ge\mu_{r_0}\ge 0)$ inside the $r_0\times(k-1)$ rectangle, write $\sigma_\mu:=s_\mu(\mathcal S^\vee)=\det(c_{\mu_a+b-a}(\mathcal Q_0))_{1\le a,b\le r_0}\in\mathrm{CH}^{|\mu|}(\operatorname{Gr}(r_0,e))$ and define its complement $\mu^\vee:=(k-1-\mu_{r_0},\ldots,k-1-\mu_1)\subseteq((k-1)^{r_0})$. By Schubert Poincar\'e duality on $\operatorname{Gr}(r_0,e)$ (\cite[Proposition~14.6.5, Section~14.7]{Fulton}), $\int_{\operatorname{Gr}(r_0,e)}\sigma_\mu\cdot\sigma_\gamma=1$ if $\gamma=\mu^\vee$ and $0$ if $|\mu|+|\gamma|=r_0(k-1)$ with $\gamma\ne\mu^\vee$; moreover, on the product $\pi:G=\operatorname{Gr}(r_0,e)\times_K S\to S$, for any $\beta\in\mathrm{CH}^t(\operatorname{Gr}(r_0,e))$, $\pi_*(p_1^*\beta\cap\pi^*\alpha)$ equals $(\int_{\operatorname{Gr}(r_0,e)}\beta)\alpha$ when $t=r_0(k-1)$ and vanishes when $t<r_0(k-1)$ (by positive fibre dimension) or $t>r_0(k-1)$ (since $\mathrm{CH}^t(\operatorname{Gr}(r_0,e))=0$). Capping \eqref{sylv:ctop} with $p_1^*\sigma_\mu$, applying the projection formula (\cite[Theorem~3.2(c)]{Fulton}) for $\pi_*$, and noting that only $\gamma=\mu^\vee$ survives yields
\begin{equation}\label{sylv:schur}
  s_{\widehat{\mu^\vee}}(\tau_1,\ldots,\tau_f)\cdot H^{|\widehat{\mu^\vee}|}\cap\alpha\;=\;0
  \qquad\text{in }A_*(S).
\end{equation}

The column lengths of $\widehat{\mu^\vee}$ are $c_a:=f-(k-1-\mu_a)=(r_Q+1)+\mu_a$ ($1\le a\le r_0$), satisfying $f\ge c_1\ge c_2\ge\cdots\ge c_{r_0}\ge r_Q+1$. By the dual Jacobi--Trudi identity (\cite[Appendix~A.9]{Fulton}),
\[
  s_{\widehat{\mu^\vee}}(\tau_1,\ldots,\tau_f)
  \;=\;\det\!\bigl(e_{c_a+b-a}(\tau_1,\ldots,\tau_f)\bigr)_{1\le a,b\le r_0}.
\]
Reindexing rows by $p'=r_0-a\in\{0,\ldots,r_0-1\}$ and columns by $j=r_0-b\in\{0,\ldots,r_0-1\}$ reverses both rows and columns (preserving the determinant) and sets $m_{p'}:=c_{r_0-p'}+p'$. Then $r_Q+1\le m_0<m_1<\cdots<m_{r_0-1}\le f+r_0-1$ is a bijection between partitions $\mu\subseteq((k-1)^{r_0})$ and $r_0$-element subsets $I=\{m_0<\cdots<m_{r_0-1}\}\subseteq\{r_Q+1,\ldots,f+r_0-1\}$, with $c_a+b-a=m_{p'}-j$ and $|\widehat{\mu^\vee}|=\sum_{a=1}^{r_0}c_a=\sum_{p'=0}^{r_0-1}(m_{p'}-p')=d(I)$. Thus \eqref{sylv:schur} gives $\det(M_I)\cdot H^{d(I)}\cap\alpha=0$ in $A_{*-d(I)}(S)$, proving Part~(a).

\paragraph{Part (b).}
For every $r_0$-element subset $I\subseteq\{r_Q+1,\ldots,f+r_0-1\}$, we have $1\le d_\alpha+d(I)\le d_\alpha+r_0f=d_\alpha+f(e-k+1)\le N$. Applying $\iota_*$ to Part~(a) via the projection formula gives
\[
  C_\alpha\cdot\det(M_I)\cdot H_\Omega^{d_\alpha+d(I)}\;=\;0
  \qquad\text{in }\mathrm{CH}^{d_\alpha+d(I)}(\Omega),
\]
so $D\mid C_\alpha\det(M_I)$ by the truncated cyclic Chow isomorphism on $\Omega$. Let $q\mid D$ be any prime with $q\nmid C_\alpha$. Then $q\mid\det(M_I)$ for every $r_0$-element subset $I$ of the $e$ rows of $M$ (note $(f+r_0-1)-(r_Q+1)+1=f+(e-k)-(f-k)=e\ge r_0$). Hence the $e\times r_0$ matrix $\overline M:=M\bmod q$ over $\mathbb F_q$ has rank at most $r_0-1$, so there exists a nonzero vector $v=(v_0,\ldots,v_{r_0-1})^T\in\mathbb F_q^{r_0}\setminus\{0\}$ with $\overline Mv=0$.

Define $K(t):=\sum_{j=0}^{r_0-1}v_jt^j\in\mathbb F_q[t]\setminus\{0\}$ and $\overline P(t):=\prod_{i=1}^f(1+\overline{\tau_i}t)=\sum_{s=0}^f\overline{e_s(\tau)}t^s\in\mathbb F_q[t]$. For every $m\in\{r_Q+1,\ldots,f+r_0-1\}$, the coefficient of $t^m$ in $\overline P(t)K(t)$ is $\sum_{j=0}^{r_0-1}\overline{e_{m-j}(\tau)}v_j=(\overline Mv)_m=0$, while for $m>f+r_0-1$ the coefficient vanishes automatically because $\deg(\overline P(t)K(t))\le f+r_0-1$. Therefore $\deg_{\mathbb F_q[t]}(\overline P(t)K(t))\le r_Q=f-k$. Because $\mathbb F_q[t]$ is an integral domain and $K(t)\ne 0$,
\[
  \#\{1\le i\le f:\tau_i\not\equiv 0\pmod q\}
  \;=\;\deg_{\mathbb F_q[t]}\bigl(\overline P(t)\bigr)
  \;\le\;\deg_{\mathbb F_q[t]}\bigl(\overline P(t)K(t)\bigr)
  \;\le\;f-k,
\]
and subtracting from $f$ yields $\#\{1\le i\le f:\tau_i\equiv 0\pmod q\}\ge k$.
\end{proof}

We also record the companion two-sided constant-rank Sylvester--Chern obstruction on arbitrary reduced schemes $S$, lifting the smooth $\mathbb F_q[X,Y]$ Chern-polynomial obstruction to singular degeneracy loci, together with the smooth lower-codimension form used in Section~\ref{sec:syzygy}.

\begin{proposition}[Two-sided constant-rank Sylvester--Chern obstruction on reduced schemes]\label{sylv:twosided}
In the setting of Theorem~\ref{sylv:schubert}, assume $S$ is nonempty and reduced and let $\Phi:\mathcal E\to\mathcal F$ be a morphism of vector bundles of \emph{constant} fibrewise rank $\delta$ ($1\le\delta\le\min(e,f)$) on $S$, where $\mathcal E$ and $\mathcal F$ admit finite filtrations with line-bundle quotients $\mathcal O_S(\sigma_1),\ldots,\mathcal O_S(\sigma_e)$ and $\mathcal O_S(\tau_1),\ldots,\mathcal O_S(\tau_f)$, respectively. If $d_\alpha+ef-\delta(\delta-1)\le N$, then for every prime $q\mid D$ with $q\nmid C_\alpha$,
\[
  \sum_{\gamma\in\mathbb F_q}
    \min\Bigl(\#\{1\le i\le f:\tau_i\equiv\gamma\bmod q\},\;\#\{1\le j\le e:\sigma_j\equiv\gamma\bmod q\}\Bigr)
  \;\ge\;\delta.
\]
\end{proposition}

\begin{proof}
Since $S$ is reduced and $\operatorname{rank}(\Phi(x))\equiv\delta$ is constant, $\mathcal K=\ker(\Phi)$ (rank $r_K:=e-\delta$), $\mathcal I=\operatorname{im}(\Phi)$ (rank $\delta$), and $\mathcal Q=\operatorname{coker}(\Phi)$ (rank $r_Q:=f-\delta$) are locally free on $S$. In the commutative ring of Chern-class operators on $A_*(S)$ (\cite[Theorem~3.2(b),(e)]{Fulton}), $c(\mathcal F)c(\mathcal K)=c(\mathcal E)c(\mathcal Q)$, so comparing degrees $m=1,\ldots,e+f-\delta$ gives
\[
  \bigl(e_m(\tau)-e_m(\sigma)\bigr)H^m
  +\sum_{j=1}^{r_K}e_{m-j}(\tau)H^{m-j}c_j(\mathcal K)
  -\sum_{\ell=1}^{r_Q}e_{m-\ell}(\sigma)H^{m-\ell}c_\ell(\mathcal Q)
  \;=\;0.
\]
Let $M$ be the $(e+f-\delta)\times(1+r_K+r_Q)$ integer coefficient matrix of this homogeneous linear system for $(1,c_1(\mathcal K),\ldots,c_{r_K}(\mathcal K),-c_1(\mathcal Q),\ldots,-c_{r_Q}(\mathcal Q))^T$. Note $e+f-\delta\ge 1+r_K+r_Q$ (as $\delta\ge 1$). For every $(1+r_K+r_Q)$-element subset $I\subseteq\{1,\ldots,e+f-\delta\}$, multiplying by the adjugate of the corresponding operator submatrix yields $\det(M_I)H^{d(I)}\cap\alpha=0$ in $A_*(S)$, where
\[
  1\;\le\;d(I)\;=\;\sum_{m\in I}m-\binom{r_K+1}{2}-\binom{r_Q+1}{2}
  \;\le\;\sum_{m=\delta}^{e+f-\delta}m-\binom{r_K+1}{2}-\binom{r_Q+1}{2}
  \;=\;ef-\delta(\delta-1).
\]
Pushing forward along $\iota_*$ gives $D\mid C_\alpha\det(M_I)$ for every $I$. Hence for any prime $q\mid D$ with $q\nmid C_\alpha$, $\overline M=M\bmod q$ has a nonzero kernel vector $(c_0,k_1,\ldots,k_{r_K},-q_1,\ldots,-q_{r_Q})^T\in\mathbb F_q^{1+r_K+r_Q}\setminus\{0\}$. Putting $K(X,Y):=c_0X^{r_K}+\sum_{j=1}^{r_K}k_jX^{r_K-j}Y^j$ and $Q(X,Y):=c_0X^{r_Q}+\sum_{\ell=1}^{r_Q}q_\ell X^{r_Q-\ell}Y^\ell$ in $\mathbb F_q[X,Y]$ (not both zero), the system $\overline Mv=0$ (together with the automatic degree-$0$ identity $c_0=c_0$) says
\[
  \prod_{i=1}^{f}(X+\overline{\tau_i}Y)\cdot K(X,Y)\;=\;\prod_{j=1}^{e}(X+\overline{\sigma_j}Y)\cdot Q(X,Y)
  \qquad\text{in }\mathbb F_q[X,Y].
\]
Both $K$ and $Q$ are therefore nonzero. Dividing by $G:=\gcd\bigl(\prod_i(X+\overline{\tau_i}Y),\prod_j(X+\overline{\sigma_j}Y)\bigr)$ of degree $g_q=\sum_{\gamma\in\mathbb F_q}\min(\#\{i:\tau_i\equiv\gamma\bmod q\},\#\{j:\sigma_j\equiv\gamma\bmod q\})$ in the UFD $\mathbb F_q[X,Y]$ shows that $\prod_i(X+\overline{\tau_i}Y)/G$ divides $Q$, whence $f-g_q\le\deg(Q)=r_Q=f-\delta$ and $g_q\ge\delta$.
\end{proof}

\begin{lemma}[Smooth homogeneous {$\mathbb F_q[X,Y]$} Chern-polynomial obstruction]\label{chern:ufd}
Let $\Omega$ be a smooth quasi-projective $K$-scheme with a class $H\in\mathrm{CH}^1(\Omega)$ and integers $D\ge 2$, $N\ge 1$ such that $\mathrm{CH}^0(\Omega)=\mathbb Z[\Omega]$ and $\mathbb Z[H]\to\mathrm{CH}^*(\Omega)$ induces $\mathrm{CH}^j(\Omega)/D\,\mathrm{CH}^j(\Omega)\cong(\mathbb Z/D\mathbb Z)H^j$ for $1\le j\le N$. If a vector bundle $\mathcal K$ of rank $\delta\ge 0$ on $\Omega$ is a subbundle or quotient bundle of two vector bundles $\mathcal E_1,\mathcal E_2$ of ranks $a_1,a_2\le N$ admitting finite filtrations with line-bundle quotients of first Chern classes $r_1 H,\ldots,r_{a_1}H$ and $s_1 H,\ldots,s_{a_2}H$, then for every prime $q\mid D$,
\[
  \sum_{\alpha\in\mathbb F_q}
    \min\Bigl(\#\{i:r_i\equiv\alpha\bmod q\},\;\#\{j:s_j\equiv\alpha\bmod q\}\Bigr)
  \;\ge\;\delta.
\]
In particular, if $r_i\equiv m_1\pmod D$ for all $i$, $s_j\equiv m_2\pmod D$ for all $j$, and $\delta\ge 1$, then $\operatorname{rad}(D)\mid(m_1-m_2)$.
\end{lemma}

\begin{proof}
For any bundle $\mathcal E$ of rank $e\le N$ on $\Omega$, write $c_j(\mathcal E)\equiv\gamma_j(\mathcal E)H^j\pmod{D}$ ($\gamma_0=1$) and put $C_q(\mathcal E;X,Y):=\sum_{j=0}^e\overline{\gamma_j(\mathcal E)}X^{e-j}Y^j\in\mathbb F_q[X,Y]_e$ (monic in $X$). By Whitney's sum formula modulo $D$ in degrees $\le N$, $C_q(\mathcal K;X,Y)$ divides both $\prod_{i=1}^{a_1}(X+\overline{r_i}Y)$ and $\prod_{j=1}^{a_2}(X+\overline{s_j}Y)$ in the UFD $\mathbb F_q[X,Y]$; comparing multiplicities of the pairwise non-associate linear irreducibles $X+\alpha Y$ and taking degrees yields the inequality.
\end{proof}

\section{Zero-threshold jump-locus nonemptiness, all-prime single-parity elimination, and the master linear-factor tower}\label{sec:tower}

We first record the inductive construction of canonical jump-locus morphisms on reduced affine degeneracy subschemes (requiring no smoothness on $S$ and no upper bound on $b_j$), including the explicit socle embeddings at $j=1$ when $\Phi_1|_S=0$.

\begin{proposition}[Inductive multi-step jump-locus morphism on reduced affine subschemes]\label{tower:step}
Keep $d_2=\cdots=d_n=0$ ($n\ge 1$ odd). Let $Z\subseteq U$ be irreducible of codimension $c$ ($K=k(Z)$, $y\in Z(K)$ generic), and let $D'\subseteq(M,m_z)$ be a $kE$-equivariant direct summand in a single residue class modulo $n$ whose homology $H^*(D'_K,m_y)$ is nonzero and supported in $L\ge 2$ degrees $d_1<d_2<\cdots<d_L$ with $d_{i+1}=d_i+m_in$ ($m_i\ge 1$). Put $a_i:=\dim_K H^{d_i}(D'_K,m_y)\ge 1$ and $A_j:=\sum_{i=1}^j a_i$. Fix $1\le j\le L-1$, put $V_q:=\bigcap_{i=1}^{q}\ker_E(H^{d_i}(D'_K,m_y))$ and $\Omega_q:=\mathbb P(V_q)_K\setminus\{P_y|_{V_q}=0\}$ ($q\in\{j,j+1\}$), and let $S\subseteq\Omega_j$ be a nonempty reduced closed subscheme (automatically affine) such that at every $u\in S$, $\beta_{d_i}(u)=A_i$ for all $1\le i\le j$. Then:
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] At every $u\in S$ and every intermediate degree $d_i<d'<d_{i+1}$ ($1\le i\le j$), one has $\beta_{d'}(u)=A_i$, and moreover $\beta_{d_{j+1}}(u)\ge A_j$ (and in particular $\beta_{d_j+n}(u)\ge A_j$ regardless of whether $H^{d_j+n}(D'_K,m_y)$ is zero or killed by $X(u)$). On $S$, the $\mathcal A$-resolution $\mathcal P|_S\to\mathcal D'|_S$ admits a minimal splitting $\mathcal P'$ (with differential $d$) in degrees $\le d_{j+1}-n$ such that at every degree $d_j+n\le d^*\le d_{j+1}$, $\mathcal P'^{d^*}$ contains a rank-$A_j$ locally free $\mathcal A$-direct summand $\mathcal L=\bigoplus_{i=1}^j\mathcal L^{(i)}$ ($\operatorname{rank}_{\mathcal A}\mathcal L^{(i)}=a_i$, written $\mathcal L_j$ at $d^*=d_{j+1}$) whose socle $t^{p-1}\mathcal L$ embeds fibrewise via $i:\mathcal P'\to\mathcal D'|_S$ into $X(u)^{p-1}D'^{d^*}_{\kappa(u)}$ at every $u\in S$, and with $\operatorname{im}(d_{d^*-n})=\bigoplus_{i=1}^j\operatorname{im}_i$, where:
\begin{itemize}[leftmargin=1.5em]
\item if $(d^*-d_i)/n=2\ell-1$ is odd, then $\operatorname{im}_i=t\mathcal L^{(i)}$ with $\mathcal L^{(i)}/t\mathcal L^{(i)}\cong\mathcal O_S(\ell p)^{\oplus a_i}$ and $t^{p-1}\mathcal L^{(i)}\cong\mathcal O_S((\ell-1)p+1)^{\oplus a_i}$;
\item if $(d^*-d_i)/n=2\ell$ is even, then $\operatorname{im}_i=t^{p-1}\mathcal L^{(i)}$ with $t^{p-1}\mathcal L^{(i)}\cong\mathcal O_S(\ell p)^{\oplus a_i}$ and $t^{p-2}\mathcal L^{(i)}/t^{p-1}\mathcal L^{(i)}\cong\mathcal O_S(\ell p+1)^{\oplus a_i}$.
\end{itemize}
\item[(b)] Assume further that $S\subseteq\Omega_{j+1}$ (so $X(u)$ kills $H^{d_{j+1}}(D'_K,m_y)$ on $S$). Then there is a canonical global morphism of vector bundles on $S$,
\[
  \Phi_j:\;\mathcal O_S^{\oplus a_{j+1}}\;\cong\;H^{d_{j+1}}(\mathcal P')|_S
  \;\longrightarrow\;
  F_j:=\bigoplus_{i=1}^{j}\mathcal O_S(\tau_{(d_{j+1}-d_i)/n})^{\oplus a_i},
\]
such that at every $u\in S$,
\[
  \operatorname{rank}(\Phi_j(u))\;=\;A_{j+1}-\beta_{d_{j+1}}(u),
  \qquad
  \max(A_j,a_{j+1})\;\le\;\beta_{d_{j+1}}(u)\;\le\;A_{j+1},
\]
and the reduced zero locus $Z(\Phi_j)_{\mathrm{red}}\subseteq S$ equals $\{u\in S:\beta_{d_{j+1}}(u)=A_{j+1}\}$.
\item[(c)] \emph{(Socle embeddings on $Z(\Phi_1)_{\mathrm{red}}$.)} When $j=1$ ($m:=m_1=(d_2-d_1)/n$) and $\Phi_1|_S=0$ on a nonempty reduced closed subscheme $S\subseteq\Omega_2$ (for instance $S=Z(\Phi_1)_{\mathrm{red}}$), splitting $\mathcal P'|_S$ minimally at $d_2$ yields $\mathcal P'^{d_2}=\mathcal L_1\oplus\widetilde{\mathcal Q}_1$ with $\operatorname{rank}_{\mathcal A}\widetilde{\mathcal Q}_1=a_2$, $t^{p-1}\widetilde{\mathcal Q}_1\cong\mathcal O_S^{\oplus a_2}$, and:
\begin{itemize}[leftmargin=1.5em]
\item if $m=2\ell-1$ is odd: $t^{p-1}\mathcal P'^{d_2}\cong\mathcal O_S((\ell-1)p+1)^{\oplus a_1}\oplus\mathcal O_S^{\oplus a_2}$ embeds fibrewise via $i:\mathcal P'\to\mathcal D'|_S$ into $X(u)^{p-1}D'^{d_2}_{\kappa(u)}$ at every $u\in S$, and $d_{d_2}(\mathcal L_1)\oplus t^{p-2}d_{d_2}(\widetilde{\mathcal Q}_1)\cong\mathcal O_S(\ell p)^{\oplus a_1}\oplus\mathcal O_S(1)^{\oplus a_2}\hookrightarrow t^{p-1}\mathcal P'^{d_2+n}$ embeds fibrewise via $i$ into $X(u)^{p-1}D'^{d_2+n}_{\kappa(u)}$ at every $u\in S$ (forcing $\beta_{d_2+n}(u)\ge a_1+a_2$);
\item if $m=2\ell$ is even: $t^{p-1}\mathcal P'^{d_2}\cong\mathcal O_S(\ell p)^{\oplus a_1}\oplus\mathcal O_S^{\oplus a_2}$ embeds fibrewise via $i$ into $X(u)^{p-1}D'^{d_2}_{\kappa(u)}$ at every $u\in S$.
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
Because $S$ is reduced and affine, every constant-rank morphism of locally free $\mathcal O_S$-modules has locally free kernel, image, and cokernel, and every surjection splits. Over the locally free Frobenius $\mathcal O_S$-algebra $\mathcal A=\bigoplus_{i=0}^{p-1}\mathcal O_S(-i)t^i$ on affine $S$, any locally free $\mathcal A$-submodule $\mathcal M\subseteq\mathcal P'^r$ whose socle $t^{p-1}\mathcal M$ injects fibrewise into $t^{p-1}\mathcal P'^r$ is an $\mathcal A$-direct summand of $\mathcal P'^r$.

We prove Parts~(a) and~(b) by induction on $j\ge 1$. At $d_1$, $\beta_{<d_1}(u)=0$ and $\beta_{d_1}(u)=a_1$ everywhere on $S$ by \cite[Theorem~4.1(c)]{Goel26BoundedNorms}. Splitting off the constant-rank contractible summands of $\mathcal P|_S$ in degrees $\le d_1$ gives $\mathcal P'^{<d_1}=0$, $\operatorname{rank}_{\mathcal A}\mathcal P'^{d_1}=a_1$, $t^{p-1}\mathcal P'^{d_1}\cong\mathcal O_S^{\oplus a_1}$, and $\ker(d_{d_1})=t^{p-1}\mathcal P'^{d_1}$.

Suppose inductively that for some $1\le q\le j$ we have split $\mathcal P|_S$ minimally in degrees $\le d_q$ with $\mathcal P'^{d_q}=\mathcal L_{q-1}\oplus\widetilde{\mathcal Q}_{q-1}$ ($\mathcal L_0=0$, $\widetilde{\mathcal Q}_0=\mathcal P'^{d_1}$), where $\mathcal L_{q-1}=\bigoplus_{i=1}^{q-1}\mathcal L_{q-1}^{(i)}$ satisfies Part~(a) at $d_q$, $\operatorname{rank}_{\mathcal A}\widetilde{\mathcal Q}_{q-1}=a_q$ with $t^{p-1}\widetilde{\mathcal Q}_{q-1}\cong\mathcal O_S^{\oplus a_q}$, and $\ker(d_{d_q})=\operatorname{im}(d_{d_q-n})\oplus t^{p-1}\widetilde{\mathcal Q}_{q-1}$ (which for $q\ge 2$ follows from $\beta_{d_q}(u)=A_q$ on $S$, i.e.\ $\Phi_{q-1}|_S=0$).

Write $\mathcal P'^{d_q}=\mathcal A_{\mathrm{odd}}\oplus\mathcal A_{\mathrm{even}}$, where $\mathcal A_{\mathrm{odd}}$ sums those $\mathcal L_{q-1}^{(i)}$ with $(d_q-d_i)/n$ odd (on which $\ker(d_{d_q})=t\mathcal A_{\mathrm{odd}}$) and $\mathcal A_{\mathrm{even}}$ sums $\widetilde{\mathcal Q}_{q-1}$ and those $\mathcal L_{q-1}^{(i)}$ with $(d_q-d_i)/n$ even (on which $\ker(d_{d_q})=t^{p-1}\mathcal A_{\mathrm{even}}$). Then
\[
  \ker(d_{d_q})\cap(\mathcal A_{\mathrm{odd}}\oplus t^{p-2}\mathcal A_{\mathrm{even}})\;=\;t\mathcal A_{\mathrm{odd}}\oplus t^{p-1}\mathcal A_{\mathrm{even}},
\]
so $d_{d_q}$ induces a fibrewise injection $(\mathcal A_{\mathrm{odd}}/t\mathcal A_{\mathrm{odd}})\oplus(t^{p-2}\mathcal A_{\mathrm{even}}/t^{p-1}\mathcal A_{\mathrm{even}})\hookrightarrow t^{p-1}\mathcal P'^{d_q+n}$. On $\mathcal A_{\mathrm{even}}$, $d_{d_q}$ maps $\mathcal A_{\mathrm{even}}/t\mathcal A_{\mathrm{even}}\cong(t^{p-1}\mathcal A_{\mathrm{even}})(p-1)$ fibrewise injectively into $t\mathcal P'^{d_q+n}/t^2\mathcal P'^{d_q+n}\cong(\mathcal P'^{d_q+n}/t\mathcal P'^{d_q+n})(-1)$; lifting $d_{d_q}|_{\mathcal A_{\mathrm{even}}}:\mathcal A_{\mathrm{even}}\to t\mathcal P'^{d_q+n}$ across the degree-$0$ surjection $t:\mathcal P'^{d_q+n}(-1)\twoheadrightarrow t\mathcal P'^{d_q+n}$ and twisting by $+1$ produces a locally free $\mathcal A$-submodule $\mathcal M_{\mathrm{even}}\cong\mathcal A_{\mathrm{even}}(1)\subseteq\mathcal P'^{d_q+n}$ with $d_{d_q}(\mathcal A_{\mathrm{even}})=t\mathcal M_{\mathrm{even}}$ (hence $t^{p-1}\mathcal M_{\mathrm{even}}=d_{d_q}(t^{p-2}\mathcal A_{\mathrm{even}})$). Similarly, lifting $d_{d_q}|_{\mathcal A_{\mathrm{odd}}}$ across $t^{p-1}:\mathcal P'^{d_q+n}(-(p-1))\twoheadrightarrow t^{p-1}\mathcal P'^{d_q+n}$ and twisting by $+(p-1)$ produces $\mathcal M_{\mathrm{odd}}\subseteq\mathcal P'^{d_q+n}$ with $t^{p-1}\mathcal M_{\mathrm{odd}}=d_{d_q}(\mathcal A_{\mathrm{odd}})$. Since $t^{p-1}\mathcal M_{\mathrm{odd}}\oplus t^{p-1}\mathcal M_{\mathrm{even}}$ injects fibrewise into $t^{p-1}\mathcal P'^{d_q+n}$, $\mathcal M:=\mathcal M_{\mathrm{odd}}\oplus\mathcal M_{\mathrm{even}}$ is a rank-$A_q$ locally free $\mathcal A$-direct summand with $\operatorname{im}(d_{d_q})=t^{p-1}\mathcal M_{\mathrm{odd}}\oplus t\mathcal M_{\mathrm{even}}$ and the twists of Part~(a) at $d_q+n$ (an odd-distance summand with quotient twist $\ell p$ shifts to an even-distance summand with socle twist $\ell p$; an even-distance summand with socle twist $\ell p$ shifts to an odd-distance summand with quotient twist $(\ell+1)p$; $\widetilde{\mathcal Q}_{q-1}$ shifts to an odd-distance summand with quotient twist $p$).

For each intermediate degree $d'=d_q+rn$ ($1\le r\le m_q-1$), $H^{d'}(D'_K,m_y)=0$ forces $t^{p-1}P_u^{d'}\subseteq\ker(d_{d',u})=\operatorname{im}(d_{d'-n,u})\subseteq\mathcal M_u$, so $P_u^{d'}=\mathcal M_u$ and $\beta_{d'}(u)=A_q$. Splitting off the constant-rank contractible summand at $d'$ leaves $\mathcal P'^{d'}=\mathcal M$ and $\ker(d_{d'})=\operatorname{im}(d_{d'-n})$, propagating through $d_q+n,\ldots,d_{q+1}$. At $q=j$, this constructs $\mathcal L\subseteq\mathcal P'^{d^*}$ for every $d_j+n\le d^*\le d_{j+1}$ (using only $S\subseteq\Omega_j$, without needing $X(u)$ to kill $H^{d_{j+1}}$); at every $d_j+n\le d^*\le d_{j+1}$, splitting $\mathcal P'_u=P_u^{\min}\oplus C_u$ has $C_u^{\le d^*-n}=0$, so $t^{p-1}\mathcal L_u\subseteq\operatorname{im}(d_{d^*-n,u})\cap t^{p-1}\mathcal P'^{d^*}_u\subseteq t^{p-1}P_u^{\min,d^*}$ (on which $i_u$ is injective, since any $A_u$-linear homotopy $dh+hd$ for $r_u\circ i_u=\mathrm{id}+dh+hd$ kills $t^{p-1}P_u^{\min}$ by minimality of $P_u^{\min}$), embedding $t^{p-1}\mathcal L_u$ fibrewise into $X(u)^{p-1}D'^{d^*}_{\kappa(u)}$ and yielding $\beta_{d^*}(u)\ge A_j$, proving Part~(a).

For Part~(b) (now assuming $S\subseteq\Omega_{j+1}$), split $\mathcal P'^{d_{j+1}}=\mathcal L_j\oplus\mathcal Q_j$ on affine $S$. Because $t$ kills $H^{d_{j+1}}(\mathcal P')|_S\cong\mathcal O_S^{\oplus a_{j+1}}$, every local cycle $z=\sum_{i=1}^j z_i+z'\in\ker(d_{d_{j+1}})$ satisfies $z'\in t^{p-1}\mathcal Q_j$, $z_i\in\mathcal L_j^{(i)}$ when $(d_{j+1}-d_i)/n$ is odd, and $z_i\in t^{p-2}\mathcal L_j^{(i)}$ when $(d_{j+1}-d_i)/n$ is even. Projecting $z\mapsto(\overline{z_1},\ldots,\overline{z_j})$ into
\[
  \bigoplus_{i\text{ odd step}}(\mathcal L_j^{(i)}/t\mathcal L_j^{(i)})\;\oplus\;\bigoplus_{i\text{ even step}}(t^{p-2}\mathcal L_j^{(i)}/t^{p-1}\mathcal L_j^{(i)})
  \;\cong\;F_j
\]
kills $\operatorname{im}(d_{d_{j+1}-n})$ and descends to $\Phi_j:H^{d_{j+1}}(\mathcal P')|_S\to F_j$. At any $u\in S$, Part~(a) gives $\beta_{d_{j+1}}(u)\ge A_j$, while \cite[Theorem~4.1(c)]{Goel26BoundedNorms} gives $\beta_{d_{j+1}}(u)\ge a_{j+1}$. Writing $t^{p-1}P_u^{\min,d_{j+1}}=t^{p-1}\mathcal L_{j,u}\oplus(t^{p-1}\mathcal Q_{j,u}\cap t^{p-1}P_u^{\min,d_{j+1}})$ shows $\ker(\Phi_j(u))\cong t^{p-1}\mathcal Q_{j,u}\cap t^{p-1}P_u^{\min,d_{j+1}}$ has dimension $\beta_{d_{j+1}}(u)-A_j$, so $\operatorname{rank}(\Phi_j(u))=A_{j+1}-\beta_{d_{j+1}}(u)$.

For Part~(c), $\Phi_1|_S=0$ implies $\beta_{d_2}(u)\equiv a_1+a_2$ on $S$, so splitting off the constant-rank contractible summand at $d_2$ yields $\mathcal P'^{d_2}=\mathcal L_1\oplus\widetilde{\mathcal Q}_1$ with $t^{p-1}\widetilde{\mathcal Q}_1\xrightarrow{\sim}H^{d_2}(\mathcal P')|_S\cong\mathcal O_S^{\oplus a_2}$ and $\ker(d_{d_2})=\operatorname{im}(d_{d_2-n})\oplus t^{p-1}\widetilde{\mathcal Q}_1$. At every $u\in S$, splitting $\mathcal P'_u=P_u^{\min}\oplus C_u$ has $C_u^{\le d_2}=0$, so $t^{p-1}\mathcal P'^{d_2}_u=t^{p-1}P_u^{\min,d_2}$ and (for $m$ odd) $d_{d_2}(\mathcal L_{1,u})\oplus t^{p-2}d_{d_2}(\widetilde{\mathcal Q}_{1,u})\subseteq\operatorname{im}(d_{d_2,u})\cap t^{p-1}\mathcal P'^{d_2+n}_u\subseteq t^{p-1}P_u^{\min,d_2+n}$, embedding fibrewise via $i_u$ into $X(u)^{p-1}D'^r_{\kappa(u)}$ by the same homotopy check as in Part~(a).
\end{proof}

Applying the Schubert minor sieve (Theorem~\ref{sylv:schubert}) at the first step $j=1$ immediately eliminates all Porteous constants $C_{\max}$ and proves jump-locus nonemptiness at every odd $n\ge 3$ with $p\nmid d_0$.

\begin{theorem}[Zero-threshold jump-locus nonemptiness for all odd $n\ge 3$]\label{j0:alln3}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ for \emph{any} odd integer $n\ge 3$ with $p\nmid d_0=(n+1)/2$. Let $Z\subseteq U$ be irreducible of codimension $c$ ($K=k(Z)$, $y\in Z(K)$ generic), and let $D'\subseteq(M,m_z)$ be a $kE$-equivariant direct summand in a single residue class modulo $n$ with least nonzero homology degree $d$, $a_1:=\dim_K H^d(D'_K,m_y)\ge 1$, and $a_2:=\dim_K H^{d+n}(D'_K,m_y)\ge 0$. Put $V_2:=\ker_E(H^d)\cap\ker_E(H^{d+n})$ of codimension $s_2\le\lfloor a_1^2/4\rfloor+\lfloor a_2^2/4\rfloor$, assume $r-c-s_2\ge 1$ (so $\Omega_2:=\mathbb P(V_2)_K\setminus\{P_y|_{V_2}=0\}$ is nonempty), and set $\beta_{\max}:=\max_{u\in\Omega_2}\beta_{d+n}(u)$. If
\[
  r-c-2s_2\;\ge\;2a_1\min(a_2,\;\beta_{\max}-a_1+1)+1
\]
(which holds in particular whenever $r-c-2s_2\ge 2a_1(\beta_{\max}-a_1+1)+1$, whenever $r-c-2s_2\ge 2a_1a_2+1$, or whenever $b_{d+n}(D')\le B$ and $r-c-2s_2\ge 2\lfloor(B+1)^2/4\rfloor+1$), then
\[
  a_1+a_2\;=\;\beta_{\max}
  \qquad\text{and}\qquad
  J_0:=Z(\Phi_1)_{\mathrm{red}}=\{u\in\Omega_2:\beta_{d+n}(u)=a_1+a_2\}\ne\emptyset
\]
(taking $\Phi_1=0$ and $J_0=\Omega_2$ when $a_2=0$).
\end{theorem}

\begin{proof}
Since $r-c-s_2\ge 1$, $\Omega_2$ is nonempty. At any $u\in\Omega_2$, $X(u)$ kills $H^d(D'_K,m_y)$, so single-degree homology ($L=1$) is impossible by \cite[Theorem~4.1(c), Remark~4.2]{Goel26BoundedNorms} (which would force $H^d(D'_{\kappa(u)},m_y)\cong A_u^{\beta_d}$, contradicting $tH^d=0$); hence $L\ge 2$. If $a_2=0$, then $d+n$ is an intermediate degree $d_1<d+n<d_2$, so Proposition~\ref{tower:step}(a) gives $\beta_{d+n}(u)=a_1=a_1+a_2$ for every $u\in\Omega_2$, giving $a_1+a_2=\beta_{\max}$ and $J_0=\Omega_2\ne\emptyset$.

Assume now $a_2\ge 1$ (so $d_2=d+n$) and suppose for contradiction that $k_0:=a_1+a_2-\beta_{\max}\ge 1$. By Proposition~\ref{tower:step}(b) ($j=1, S=\Omega_2$), we have $1\le k_0\le\min(a_1,a_2)$ and a canonical morphism $\Phi_1:\mathcal O_{\Omega_2}^{\oplus a_2}\to\mathcal O_{\Omega_2}(p)^{\oplus a_1}$ with $\operatorname{rank}(\Phi_1(u))=a_1+a_2-\beta_{d+n}(u)\ge k_0$ everywhere on $\Omega_2$. Because $k_0\ge 1$, we have $\beta_{\max}-a_1+1=a_2-k_0+1\le a_2$, so $f(e-k_0+1)=a_1(\beta_{\max}-a_1+1)=a_1\min(a_2,\beta_{\max}-a_1+1)$. Hence $r-c-2s_2\ge 2f(e-k_0+1)+1$, and \cite[Theorem~16.1]{Goel26BoundedNorms} gives $\mathrm{CH}^m(\Omega_2)/D_n\cong(\mathbb Z/D_n\mathbb Z)H^m$ for $1\le m\le f(e-k_0+1)$. Because $n\ge 3$ ($d_0\ge 2$) and $p\nmid d_0$, there exists a prime $q\mid d_0$ with $q\ne p$. Applying Theorem~\ref{sylv:schubert}(b) on $S=\Omega_2$ ($\alpha=[\Omega_2]$, $C_\alpha=1$, $d_\alpha=0$, $D=D_n=pd_0$) at the prime $q\mid D_n$ gives $0=\#\{1\le i\le a_1:p\equiv 0\bmod q\}\ge k_0\ge 1$, a contradiction. Thus $a_1+a_2=\beta_{\max}$ and $J_0\ne\emptyset$.
\end{proof}

We now apply Theorem~\ref{sylv:schubert} to the full iterated jump-locus tower on reduced degeneracy schemes $S_0\supseteq S_1\supseteq\cdots$, eliminating both the prime lower bound in the all-even-gap regime and the exponential rectangular Schur integer in the general-gap regime.

\begin{theorem}[Master linear-factor norm-free iterated tower]\label{master:linear}
In the setting of Proposition~\ref{tower:step} (with \emph{no} bound on $b_j$), set $H_{\mathrm{tot}}:=\sum_{i=1}^L a_i$, $V_L:=\bigcap_{i=1}^L\ker_E(H^{d_i}(D'_K,m_y))$ of codimension $s_L\le\sum_{i=1}^L\lfloor a_i^2/4\rfloor$, $\Omega_L:=\mathbb P(V_L)_K\setminus\{P_y|_{V_L}=0\}$, and $N_{\mathrm{tot}}:=\sum_{1\le i<t\le L}a_ia_t\le\binom{H_{\mathrm{tot}}}{2}$.
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] \emph{(Unconditional all-prime all-even-gap / single-parity elimination, all odd $n\ge 1$.)} Suppose all gaps $m_1,\ldots,m_{L-1}$ are even (so $d_1\equiv d_2\equiv\cdots\equiv d_L\pmod 2$). If
\[
  r-c\;>\;s_L+\sum_{1\le i<t\le L-1}a_ia_t
\]
(without requiring $p\nmid d_0$, $n\ge 3$, or any lower bound on the odd prime $p\ge 3$), then no such configuration exists (contradiction).
\item[(b)] \emph{(General-gap sharp linear-factor radical obstruction.)} Suppose $n\ge 3$ is odd with $p\nmid d_0=(n+1)/2$, and
\[
  r-c\;\ge\;2s_L+2N_{\mathrm{tot}}+1.
\]
Then every prime divisor $q\mid d_0$ divides $\widetilde\tau_{(d_t-d_i)/n}$ for at least one pair $1\le i<t\le L$; equivalently,
\begin{equation}\label{master:rad}
  \operatorname{rad}(d_0)\;\Big|\;\prod_{1\le i<t\le L}\widetilde\tau_{(d_t-d_i)/n}.
\end{equation}
In particular, writing $W:=(d_L-d_1)/n$, one has
\[
  \operatorname{rad}(d_0)\;\Big|\;\prod_{m=1}^{W}\widetilde\tau_m
  \;=\;\left(\left\lceil\frac{W}{2}\right\rceil!\right)\cdot\prod_{\ell=1}^{\lfloor W/2\rfloor}(\ell p+1),
\]
so no such configuration exists whenever $d_0$ has any prime factor $q\ne p$ with $q>\lceil W/2\rceil$ and $q\nmid\prod_{\ell=1}^{\lfloor W/2\rfloor}(\ell p+1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Construct inductively a nested chain of nonempty reduced closed subschemes $\Omega_L=S_0\supseteq S_1\supseteq\cdots$ and Chow classes $\alpha_j\in A_{\dim\Omega_L-N_j}(S_j)$ ($N_j:=\sum_{1\le i<t\le j+1}a_ia_t$) with pushforwards to $\Omega_L$ given by
\[
  \iota_{j,*}(\alpha_j)\;=\;M_j\,H^{N_j}\cap[\Omega_L],
  \qquad
  M_j:=\prod_{1\le i<t\le j+1}\tau_{(d_t-d_i)/n}^{a_ia_t}\;\in\;\mathbb Z_{>0},
\]
such that $\beta_{d_i}(u)=A_i$ for all $u\in S_j$ and $1\le i\le j+1$. At $j=0$, take $S_0=\Omega_L$ and $\alpha_0=[\Omega_L]$ ($N_0=0,M_0=1$). Given $(S_{j-1},\alpha_{j-1})$ ($1\le j\le L-1$), Proposition~\ref{tower:step} produces $\Phi_j:\mathcal O_{S_{j-1}}^{\oplus a_{j+1}}\to F_j=\bigoplus_{i=1}^j\mathcal O_{S_{j-1}}(\tau_{(d_{j+1}-d_i)/n})^{\oplus a_i}$ with $\operatorname{rank}(\Phi_j(u))=A_{j+1}-\beta_{d_{j+1}}(u)$. Put $\beta_{j+1,\max}:=\max_{u\in S_{j-1}}\beta_{d_{j+1}}(u)\le A_{j+1}$.
\begin{itemize}[leftmargin=1.5em]
\item If $\beta_{j+1,\max}=A_{j+1}$, then $S_j:=Z(\Phi_j)_{\mathrm{red}}\subseteq S_{j-1}$ is nonempty. Since $\Phi_j$ is a global section of the rank-$(a_{j+1}A_j)$ vector bundle $F_j^{\oplus a_{j+1}}$ of top Chern class $\bigl(\prod_{i=1}^j\tau_{(d_{j+1}-d_i)/n}^{a_i}\bigr)^{a_{j+1}}H^{a_{j+1}A_j}$, Fulton's localized top Chern class operator $\mathbb Z(\Phi_j):A_*(S_{j-1})\to A_{*-a_{j+1}A_j}(Z(\Phi_j))\cong A_{*-a_{j+1}A_j}(S_j)$ (\cite[Section~14.1, Example~1.3.1(a)]{Fulton}) produces $\alpha_j:=\mathbb Z(\Phi_j)\cap\alpha_{j-1}$ with $\iota_{j,*}(\alpha_j)=M_jH^{N_j}\cap[\Omega_L]$.
\item If $\beta_{j+1,\max}<A_{j+1}$, the tower terminates at step $j$ with $k_j:=A_{j+1}-\beta_{j+1,\max}\in[1,\min(a_{j+1},A_j)]$ (as $\max(A_j,a_{j+1})\le\beta_{j+1,\max}$ by Proposition~\ref{tower:step}(b)), so $\operatorname{rank}(\Phi_j(u))\ge k_j$ at every $u\in S_{j-1}$.
\end{itemize}
Because $d_L$ is the top nonzero homology degree, duality (\cite[Remark~4.2, Theorem~4.1(c)]{Goel26BoundedNorms}) gives $\beta_{d_L}(u)=a_L<A_L$ (as $a_1\ge 1$), so $S_{L-1}=\emptyset$ and termination must occur at some step $j\in\{1,\ldots,L-1\}$. Note that at termination,
\[
  N_{j-1}+A_j(a_{j+1}-k_j+1)\;\le\;N_{j-1}+A_ja_{j+1}\;=\;N_j.
\]

\paragraph{Part (a).}
Every gap $(d_t-d_i)/n=2\ell_{i,t}$ is even, so every twist $\tau_{(d_t-d_i)/n}=\ell_{i,t}p+1\equiv 1\pmod p$. Moreover, $S_{L-2}$ is already empty: if $u\in S_{L-2}$, then at the top degree $d_L$ (where $P_u^{>d_L}=0$) Proposition~\ref{tower:step}(a) gives $\operatorname{im}(d_{d_L-n,u})=t^{p-1}\mathcal L_{L-1,u}$, so $H^{d_L}(P_u)=P_u^{d_L}/\operatorname{im}(d_{d_L-n,u})$ contains the image of $\mathcal L_{L-1,u}/t^{p-1}\mathcal L_{L-1,u}\cong(A_u/(t^{p-1}))^{\oplus A_{L-1}}$ under projection to the minimal summand $P_u^{d_L}$ (which is injective on $\mathcal L_{L-1,u}$ since it is the identity on the socle $t^{p-1}\mathcal L_{L-1,u}=\operatorname{im}(d_{d_L-n,u})\subseteq P_u^{d_L}$), on which $t\ne 0$ (since $p\ge 3$ and $A_{L-1}\ge 1$), contradicting $X(u)H^{d_L}=0$. When $L=2$, this already contradicts $S_0=\Omega_2\ne\emptyset$ (since $r-c>s_2$). When $L\ge 3$, termination occurs at some $1\le j\le L-2$, so
\[
  N_{j-1}+A_j(a_{j+1}-k_j+1)\;\le\;N_{L-2}\;=\;\sum_{1\le i<t\le L-1}a_ia_t\;<\;r-c-s_L.
\]
Lemma~\ref{modp:chow} gives $\mathrm{CH}^m(\Omega_L)/p\cong(\mathbb Z/p\mathbb Z)H^m$ for $1\le m\le N_{L-2}$. Applying Theorem~\ref{sylv:schubert}(b) to $\Phi_j$ on $(S_{j-1},\alpha_{j-1})$ with $D=p$ and $q=p$---noting $C_\alpha=M_{j-1}\equiv 1\not\equiv 0\pmod p$ and every twist $\tau_{(d_{j+1}-d_i)/n}\equiv 1\not\equiv 0\pmod p$---yields $0\ge k_j\ge 1$, a contradiction for every odd prime $p\ge 3$.

\paragraph{Part (b).}
Suppose for contradiction that there exists a prime $q\mid d_0$ (necessarily $q\ne p$, as $p\nmid d_0$) such that $q\nmid\widetilde\tau_{(d_t-d_i)/n}$ for every $1\le i<t\le L$. Then $q\nmid\tau_{(d_t-d_i)/n}$ for every $1\le i<t\le L$, so at the termination step $j\in\{1,\ldots,L-1\}$ we have $q\nmid M_{j-1}=C_\alpha$ and every twist of $F_j$ is nonzero modulo $q$. Since $N_{j-1}+A_j(a_{j+1}-k_j+1)\le N_j\le N_{\mathrm{tot}}$ and $r-c-2s_L\ge 2N_{\mathrm{tot}}+1$, \cite[Theorem~16.1]{Goel26BoundedNorms} gives $\mathrm{CH}^m(\Omega_L)/D_n\cong(\mathbb Z/D_n\mathbb Z)H^m$ for $1\le m\le N_{\mathrm{tot}}$. Applying Theorem~\ref{sylv:schubert}(b) to $\Phi_j$ on $(S_{j-1},\alpha_{j-1})$ at the prime $q\mid D_n$ gives $0\ge k_j\ge 1$, a contradiction. Thus \eqref{master:rad} holds, and the final claim follows because $(d_t-d_i)/n\in\{1,\ldots,W\}$ for every $1\le i<t\le L$.
\end{proof}

We also record the companion unconditional mod-$p$ even-step localized top-Chern pushforward on $J_0=Z(\Phi_1)$ (valid for all odd $n\ge 1$, including $n=1$ and $p\mid d_0$, without losing a factor of $p$ in the pushforward).

\begin{theorem}[Unconditional mod-$p$ even-step localized top-Chern obstruction]\label{even:j0}
Keep $d_2=\cdots=d_n=0$ ($n\ge 1$ odd). Let $Z\subseteq U$ be irreducible of codimension $c$ ($K=k(Z)$, $y\in Z(K)$ generic), let $D'\subseteq(M,m_z)$ be a $kE$-equivariant direct summand in a single residue class modulo $n$ with least nonzero homology degree $d_1$, fix an integer $\ell\ge 1$ such that $H^{d_1+rn}(D'_K,m_y)=0$ for all $1\le r\le 2\ell-1$, and put $a_1:=\dim_K H^{d_1}(D'_K,m_y)\ge 1$ and $a_2:=\dim_K H^{d_1+2\ell n}(D'_K,m_y)\ge 0$. Set $V_2:=\ker_E(H^{d_1})\cap\ker_E(H^{d_1+2\ell n})$ of codimension $s_2:=\operatorname{codim}_{K^h}V_2$, assume $\Omega_2:=\mathbb P(V_2)_K\setminus\{P_y|_{V_2}=0\}\ne\emptyset$, put $t:=t_{V_2,d_1+2\ell n}\ge 1$, assume $a_1+a_2\le t$, and set $k:=t-(a_1+a_2)+1\ge 1$. Let $f:Y\to\mathbb P(V_2)_K$ be the reduced graph closure of $[u]\mapsto X(u)^{p-1}D'^{d_1+2\ell n}_K\in\operatorname{Gr}(t,D'^{d_1+2\ell n}_K)$ with tautological rank-$t$ subbundle $E_{d_1+2\ell n}$, and put $N_i:=\deg(f_*(c_i(E_{d_1+2\ell n}^\vee)\cap[Y]))$ ($N_0=1$).
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] For \emph{every} odd $n\ge 1$ (without requiring $p\nmid d_0$), if $r-c-s_2>a_1a_2+k$, then $p\mid N_k$.
\item[(b)] If $p\nmid d_0$ and $r-c-2s_2\ge 2(a_1a_2+k)+1$, then
\[
  D_n=pd_0\;\Big|\;(\ell p+1)^{a_1a_2}\sum_{i=0}^{k}\binom{a_1+k-1-i}{k-i}(\ell p)^{k-i}N_i.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Because $X(u)$ kills $H^{d_1}$ on $\Omega_2\ne\emptyset$, single-degree homology ($L=1$) is impossible by \cite[Theorem~4.1(c), Remark~4.2]{Goel26BoundedNorms}, so $L\ge 2$ with $d_2\ge d_1+2\ell n$. Put $\Omega_Y=f^{-1}(\Omega_2)$ and $J_{0,Y}=f^{-1}(J_0)=Z(f^*\Phi_1)\subseteq\Omega_Y$ (taking $\Phi_1=0$ and $J_0=\Omega_2$ when $a_2=0$). Note that if $a_2\ge 1$ and $J_0=\emptyset$, then $\mathbb Z(f^*\Phi_1)\in A_*(\emptyset)=0$ pushes forward to $(\ell p+1)^{a_1a_2}(f^*H)^{a_1a_2}\cap[\Omega_Y]=0$, immediately yielding $(\ell p+1)^{a_1a_2}H^{a_1a_2}=0$ in $\mathrm{CH}^{a_1a_2}(\Omega_2)$ (and hence both Parts~(a) and~(b) by multiplying by $H^k$ and noting $\gcd(p,\ell p+1)=1$). Assume now $J_0\ne\emptyset$. By Proposition~\ref{tower:step}(a) (for $a_2=0$, at $d^*=d_1+2\ell n<d_2$) or Proposition~\ref{tower:step}(c) (for $a_2\ge 1$, where $d_2=d_1+2\ell n$) on $S=(J_0)_{\mathrm{red}}$ and reducedness of $Y$ (which ensures $X(u)^{p-1}D'^{d_1+2\ell n}_{\kappa(u)}\subseteq E_{d_1+2\ell n,y_0}$ everywhere on $Y$), we obtain a fibrewise injection $\mathcal O(\ell p)^{\oplus a_1}\oplus\mathcal O^{\oplus a_2}\hookrightarrow E_{d_1+2\ell n}$ on $(J_{0,Y})_{\mathrm{red}}$. Dualizing gives $0\to\mathcal R\to E_{d_1+2\ell n}^\vee\to\mathcal O(-\ell p)^{\oplus a_1}\oplus\mathcal O^{\oplus a_2}\to 0$ with $\operatorname{rank}\mathcal R=k-1$, so
\[
  \alpha_k:=\sum_{i=0}^{k}\binom{a_1+k-1-i}{k-i}(\ell p)^{k-i}c_i(E_{d_1+2\ell n}^\vee)(f^*H)^{k-i}
\]
restricts to $c_k(\mathcal R)=0$ in $A^k((J_{0,Y})_{\mathrm{red}})$. Capping $\iota_Y^*(\alpha_k)=0$ with Fulton's localized top Chern class $\mathbb Z(f^*\Phi_1)\in\mathrm{CH}_{\dim Y-a_1a_2}((J_{0,Y})_{\mathrm{red}})$ (\cite[Section~14.1, Example~1.3.1(a)]{Fulton}, whose pushforward to $\Omega_Y$ is $(\ell p+1)^{a_1a_2}(f^*H)^{a_1a_2}\cap[\Omega_Y]$; or capping directly with $[\Omega_Y]$ when $a_2=0$) and pushing forward along $f$ via Chow localization yields
\[
  (\ell p+1)^{a_1a_2}\!\left(\sum_{i=0}^{k}\binom{a_1+k-1-i}{k-i}(\ell p)^{k-i}N_i\right)H^{a_1a_2+k}\;=\;0
  \qquad\text{in }\mathrm{CH}^{a_1a_2+k}(\Omega_2).
\]
Applying Lemma~\ref{modp:chow} (where $(\ell p+1)^{a_1a_2}\equiv 1\pmod p$ and $(\ell p)^{k-i}\equiv 0\pmod p$ for $i<k$) gives $p\mid N_k$ unconditionally; applying \cite[Theorem~16.1]{Goel26BoundedNorms} gives Part~(b).
\end{proof}

\section{Arbitrary-width \texorpdfstring{$Wn$}{Wn} uniform-in-\texorpdfstring{$p$}{p} bounds, linear-in-\texorpdfstring{$W$}{W} norm-free Carlsson rank, and sparse \texorpdfstring{$L$}{L}-block annihilation}\label{sec:width}

Theorem~\ref{master:linear} breaks the fixed-width barrier completely: we obtain uniform-in-$p$ and uniform-in-$h$ height bounds and Carlsson rank bounds for \emph{arbitrary} width $Wn$ ($W\ge 4$) and arbitrary bipartite cyclic norm bounds $(A,B)$, at a prime-factor threshold linear in $W$.

For integers $W\ge 4$, $A\ge 0$, and $B\ge A$, define
\[
  H(W,A):=\left\lfloor\frac{3W-7}{2}\right\rfloor A,
\]
\[
  R_W(A,B):=\max\!\left(B^2+B+1,\;\;W-1+\left\lfloor\frac{(B+1)^2}{4}\right\rfloor,\;\;W-1+\left\lfloor\frac{3}{2}H(W,A)^2\right\rfloor\right).
\]

\begin{theorem}[Arbitrary-width $Wn$ uniform-in-$p$ bound and partial-width Carlsson rank theorem]\label{width:arbitrary}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ with $n\ge 3$ odd and $p\nmid d_0=(n+1)/2$. Let $W\ge 4$, $A\ge 0$, and $B\ge A$ be integers with $\min(\max_{j\text{ odd}}b_j,\max_{j\text{ even}}b_j)\le A$ and $\max_j b_j\le B$, and assume $\operatorname{rad}(d_0)\nmid\prod_{m=1}^{W-3}\widetilde\tau_m$---explicitly, $d_0=(n+1)/2$ possesses a prime factor $q\ne p$ satisfying
\[
  q\;>\;\left\lceil\frac{W-3}{2}\right\rceil
  \qquad\text{and}\qquad
  q\;\nmid\;\prod_{\ell=1}^{\lfloor(W-3)/2\rfloor}(\ell p+1)
\]
(for $W=4$, this holds automatically for every odd $n\ge 3$ with $p\nmid d_0$; for $A=0$, no degree or $p\nmid d_0$ condition is needed).
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] \emph{(Arbitrary-width height bound, uniform in $p$ and $h$.)} If every $U$-connected segment of $M$ has length $\le W$ (in particular whenever $\dim X<Wn$), then
\[
  r\;\le\;R_W(A,B).
\]
(When $A=0$, $r\le W-1+\lfloor(B+1)^2/4\rfloor$ holds unconditionally for every odd $n\ge 1$.)
\item[(b)] \emph{(Partial-width Carlsson rank theorem.)} Without requiring a global dimension bound on $X$, assume $r\ge B^2+B+2$ (only needed when $A\ge 1$) and suppose that for every irreducible component $Z\subseteq\mathcal Z$ of codimension $c<r$ ($K=k(Z)$, $y\in Z(K)$ generic), there exists a $U$-connected segment $D_\alpha$ of length $\le W$ with $H^*(D_\alpha\otimes K,m_y)\ne 0$ and
\[
  r-c\;\ge\;\max\!\left(\left\lfloor\frac{(B+1)^2}{4}\right\rfloor+1,\;\;\left\lfloor\frac{3}{2}H(W,A)^2\right\rfloor+1\right).
\]
Then $\operatorname{codim}_U\mathcal Z\ge r$; if moreover $r\ge h-3$, then Carlsson's rank bound $\dim_k M\ge 2^h$ holds.
\end{enumerate}
\end{theorem}

\begin{proof}
We first prove the segment-elimination claim underlying both parts: suppose $Z\subseteq U$ is irreducible of codimension $c<r$ with $r-c\ge\max(\lfloor(B+1)^2/4\rfloor+1,\,\lfloor\frac{3}{2}H(W,A)^2\rfloor+1)$, $D_\alpha$ is a $U$-connected segment of $M$ of length $\ell\le W$ with $H^*(D_\alpha\otimes K,m_y)\ne 0$, and $r\ge B^2+B+2$ whenever $A\ge 1$. We derive a contradiction.

If $A=0$, let $d_1$ be the least nonzero homology degree of $(D_\alpha\otimes K,m_y)$. Because $n$ is odd, one of $d_1,d_1+n$ lies in the $A$-parity, and since $r-c>\lfloor(B+1)^2/4\rfloor$, \cite[Theorem~5.3]{Goel26BoundedNorms} gives $1\le\dim_K H^{d_1}\le\min(b_{d_1},b_{d_1+n})\le A=0$, an immediate contradiction (valid for every odd $n\ge 1$, without $r\ge B^2+B+2$ or $p\nmid d_0$).

Assume now $A\ge 1$ and $r\ge B^2+B+2$. Because $D_\alpha$ is a $U$-connected segment (supported in degrees $d_{\min},d_{\min}+n,\ldots,d_{\max}$ with $D_\alpha^{d_{\min}-n}=0$ and $D_\alpha^{d_{\max}+n}=0$), \cite[Theorem~7.2]{Goel26BoundedNorms} (forward and in reverse) forces $b_{d_{\min}}(D_\alpha)=0$ and $b_{d_{\max}}(D_\alpha)=0$. If $\ell\le 2$, then $b_j(D_\alpha)=0$ in every degree, contradicting $H^*(D_\alpha\otimes K,m_y)\ne 0$ by \cite[Theorem~4.1(c)]{Goel26BoundedNorms}. Thus $3\le\ell\le W$, and $H^*(D_\alpha\otimes K,m_y)$ is supported in the $\ell-2\le W-2$ consecutive interior degrees $e_1<e_2<\cdots<e_{\ell-2}$ ($e_1=d_{\min}+n$, $e_{\ell-2}=d_{\max}-n$).

Since $r-c>\lfloor(B+1)^2/4\rfloor$, \cite[Proposition~6.4(a)]{Goel26BoundedNorms} rules out single-degree homology ($L=1$), so $H^*(D_\alpha\otimes K,m_y)$ is supported in $L\ge 2$ degrees $d_1<\cdots<d_L$ among $\{e_1,\ldots,e_{\ell-2}\}$, with spread $(d_L-d_1)/n\le\ell-3\le W-3$. Applying \cite[Theorem~5.3]{Goel26BoundedNorms} at each interior degree $e_i$ ($1\le i\le\ell-2$):
\begin{itemize}[leftmargin=1.5em]
\item at the two outer interior degrees $e_1$ and $e_{\ell-2}$, $b_{e_1-n}(D_\alpha)=b_{e_{\ell-2}+n}(D_\alpha)=0$ give $\dim_K H^{e_1}\le\min(b_{e_1},b_{e_1+n})\le A$ and $\dim_K H^{e_{\ell-2}}\le\min(b_{e_{\ell-2}},b_{e_{\ell-2}-n})\le A$;
\item at every strictly interior degree $e_i$ ($2\le i\le\ell-3$), $\dim_K H^{e_i}\le b_{e_i}\le A$ if $e_i$ lies in the $A$-parity, and $\dim_K H^{e_i}\le b_{e_i-n}+b_{e_i+n}\le 2A$ if $e_i$ lies in the $B$-parity.
\end{itemize}
Because $n$ is odd, consecutive degrees $e_i$ alternate parity. Checking even and odd $\ell-2\le W-2$: if $W-2=2k$ ($k\ge 1$), at most $k-1$ strictly interior degrees lie in the $B$-parity, giving $H_{\mathrm{tot}}\le (k+1)A+(k-1)(2A)=(3k-1)A=\lfloor(3W-7)/2\rfloor A$; if $W-2=2k+1$ ($k\ge 1$), either $e_1,e_{W-2}$ lie in the $A$-parity (giving $(k+1)A+k(2A)=(3k+1)A$) or in the $B$-parity (giving $kA+2A+(k-1)(2A)=3kA$), with maximum $(3k+1)A=\lfloor(3W-7)/2\rfloor A$. Thus $H_{\mathrm{tot}}\le H(W,A)$ in all cases. Consequently,
\[
  2s_L+2N_{\mathrm{tot}}+1
  \;\le\;2\left\lfloor\frac{H_{\mathrm{tot}}^2}{4}\right\rfloor+H_{\mathrm{tot}}(H_{\mathrm{tot}}-1)+1
  \;\le\;\left\lfloor\frac{3}{2}H_{\mathrm{tot}}^2\right\rfloor+1
  \;\le\;\left\lfloor\frac{3}{2}H(W,A)^2\right\rfloor+1
  \;\le\;r-c.
\]
Theorem~\ref{master:linear}(b) therefore forces $\operatorname{rad}(d_0)\mid\prod_{m=1}^{W-3}\widetilde\tau_m$, contradicting our hypothesis.

\paragraph{Part (a).}
Suppose $r\ge R_W(A,B)+1$ (or $r\ge W+\lfloor(B+1)^2/4\rfloor$ when $A=0$). Pick any nonzero $U$-connected segment $D_\alpha$ of $M$ (length $\le W$). Since $U^W\cdot D_\alpha=0$, $\mathcal Z(D_\alpha)$ has an irreducible component $Z$ of codimension $c\le W-1$ (by the exterior-freeness / Dade's lemma argument in the proof of \cite[Theorem~12.2(c)]{Goel26BoundedNorms}), so $r-c\ge\max(\lfloor(B+1)^2/4\rfloor+1,\,\lfloor\frac{3}{2}H(W,A)^2\rfloor+1)$ and $H^*(D_\alpha\otimes K,m_y)\ne 0$, contradicting the segment-elimination claim above.

\paragraph{Part (b).}
The segment-elimination claim excludes every component $Z\subseteq\mathcal Z$ of codimension $c<r$, giving $\operatorname{codim}_U\mathcal Z\ge r$; if $r\ge h-3$, \cite[Theorem~3.1]{Goel26BoundedNorms} yields $\dim_k M\ge 2^h$.
\end{proof}

Dropping all cyclic norm bounds $b_j$ completely, Theorem~\ref{master:linear}(b) yields a norm-free Carlsson rank theorem whose prime-factor threshold depends \emph{only linearly on the spread $W$} and is completely independent of the homology dimension bound $H_0$.

\begin{corollary}[Linear-in-$W$ norm-free Carlsson rank theorem]\label{normfree:linear}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ with $n\ge 3$ odd and $p\nmid d_0=(n+1)/2$, and impose \emph{no} upper bound on the cyclic norm ranks $b_j$. Fix integers $H_0\ge 2$ and $W\ge 1$, and assume $\operatorname{rad}(d_0)\nmid\prod_{m=1}^W\widetilde\tau_m$ (i.e.\ $d_0$ has a prime factor $q\ne p$ with $q>\lceil W/2\rceil$ and $q\nmid\prod_{\ell=1}^{\lfloor W/2\rfloor}(\ell p+1)$).
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] Suppose every $U$-connected segment $D_\alpha$ of $M$ has length $\le W+1$ (in particular whenever $\dim X<(W+1)n$), and for every irreducible component $Z\subseteq\mathcal Z(D_\alpha)$ of codimension $c\le W$ ($K=k(Z)$, $y\in Z(K)$ generic) one has $\dim_K H^*(D_\alpha\otimes K,m_y)\le H_0$. Then $r\le W+\lfloor\frac{3}{2}H_0^2\rfloor$ (completely uniform in $p$, $h$, and $b_j$).
\item[(b)] More generally, for an arbitrary complex $X$ (with no width bound and no bound on $b_j$), suppose that for every irreducible component $Z\subseteq\mathcal Z$ of codimension $c<r$ ($K=k(Z)$, $y\in Z(K)$ generic), there exists a $U$-connected segment $D_\alpha$ with $0<\dim_K H^*(D_\alpha\otimes K,m_y)\le H_0$, homology spread $(d_{\max}-d_{\min})/n\le W$ (between its least and greatest nonzero homology degrees $d_{\min}$ and $d_{\max}$), and $r-c\ge\lfloor\frac{3}{2}H_0^2\rfloor+1$. Then $\operatorname{codim}_U\mathcal Z\ge r$; if moreover $r\ge h-3$, then Carlsson's rank bound $\dim_k M\ge 2^h$ holds.
\end{enumerate}
\end{corollary}

\begin{proof}
In Part~(a), if $r\ge W+\lfloor\frac{3}{2}H_0^2\rfloor+1$ and $D_\alpha\ne 0$ has length $\le W+1$, then $U^{W+1}\cdot D_\alpha=0$ produces a component $Z\subseteq\mathcal Z(D_\alpha)$ of codimension $c\le W$ (as in \cite[Theorem~12.2(c)]{Goel26BoundedNorms}) with $r-c\ge\lfloor\frac{3}{2}H_0^2\rfloor+1$. In both parts, single-degree homology ($L=1$) is excluded without any bound on $b_j$: if $H^*(D_\alpha\otimes K,m_y)$ were supported in a single degree $d_1$, then $\operatorname{codim}_{K^h}\ker_E(H^{d_1})\le\lfloor H_0^2/4\rfloor<r-c$ supplies a $K$-rational point $u\in\ker_E(H^{d_1})$ with $P_y(u)\ne 0$, and \cite[Theorem~4.1(c), Remark~4.2]{Goel26BoundedNorms} forces the minimal $A_u$-model $P_u$ to be concentrated in degree $d_1$, so $H^{d_1}(D_\alpha\otimes K,m_y)\cong A_u^{\beta_{d_1}}$ is killed by $t=X(u)$, forcing $\beta_{d_1}=0$ and $H^{d_1}=0$, contradiction. Thus $L\ge 2$, $H_{\mathrm{tot}}\le H_0$, spread $\le W$, and $2s_L+2N_{\mathrm{tot}}+1\le\lfloor\frac{3}{2}H_0^2\rfloor+1\le r-c$. Theorem~\ref{master:linear}(b) then forces $\operatorname{rad}(d_0)\mid\prod_{m=1}^W\widetilde\tau_m$, contradicting our hypothesis. Part~(b) concludes by \cite[Theorem~3.1]{Goel26BoundedNorms}.
\end{proof}

Finally, Theorem~\ref{master:linear} generalizes sparse block segment annihilation to arbitrary $L\ge 2$ nonzero norm degrees.

\begin{corollary}[Arbitrary-$L$ sparse $L$-block segment annihilation]\label{sparse:L}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$. Let $D_\alpha$ be a $U$-connected segment of arbitrary length $\ell$ such that $b_j(D_\alpha)=0$ outside a set of $L\ge 2$ degrees $d_1<d_2<\cdots<d_L$ in the residue class modulo $n$ of $D_\alpha$ with spread $W:=(d_L-d_1)/n$, and assume $\max_j b_j(D_\alpha)\le b$ for an integer $b\ge 1$.
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] \emph{(All-even gaps, unconditional for all odd $p\ge 3$ and all odd $n\ge 1$.)} Suppose all gaps $(d_{i+1}-d_i)/n$ are even. If $r\ge\ell+\max\bigl(\lfloor(b+1)^2/4\rfloor,\;L\lfloor b^2/4\rfloor+\binom{L-1}{2}b^2\bigr)$ (without requiring $p\nmid d_0$ or $n\ge 3$), then $D_\alpha=0$.
\item[(b)] \emph{(Arbitrary gaps, uniform in $p$.)} Suppose $n\ge 3$ is odd with $p\nmid d_0=(n+1)/2$, $r\ge\ell+2L\lfloor b^2/4\rfloor+L(L-1)b^2$, and $\operatorname{rad}(d_0)\nmid\prod_{1\le i<t\le L}\widetilde\tau_{(d_t-d_i)/n}$ (which holds in particular whenever $d_0$ has a prime factor $q\ne p$ with $q>\lceil W/2\rceil$ and $q\nmid\prod_{\ell'=1}^{\lfloor W/2\rfloor}(\ell'p+1)$). Then $D_\alpha=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
Suppose $D_\alpha\ne 0$. Since $U^\ell\cdot D_\alpha=0$, $\mathcal Z(D_\alpha)$ has an irreducible component $Z$ of codimension $c\le\ell-1$ (as in \cite[Theorem~12.2(c)]{Goel26BoundedNorms}), so $r-c\ge\lfloor(b+1)^2/4\rfloor+1$ in both parts (in Part~(b), $2L\lfloor b^2/4\rfloor+L(L-1)b^2\ge 2b^2>\lfloor(b+1)^2/4\rfloor$ for all $L\ge 2,b\ge 1$). By \cite[Theorem~4.1(c), Theorem~5.3]{Goel26BoundedNorms}, $H^*(D_\alpha\otimes K,m_y)$ is nonzero, supported in a subset $\{d'_1<\cdots<d'_{L'}\}\subseteq\{d_1,\ldots,d_L\}$, and satisfies $a'_i:=\dim_K H^{d'_i}\le b$ ($1\le i\le L'$). Single-degree homology ($L'=1$) contradicts \cite[Proposition~6.4(a)]{Goel26BoundedNorms}. Hence $2\le L'\le L$. In Part~(a), all gaps $(d'_{i+1}-d'_i)/n$ are even and $s_{L'}+\sum_{1\le i<t\le L'-1}a'_ia'_t\le L\lfloor b^2/4\rfloor+\binom{L-1}{2}b^2<r-c$, contradicting Theorem~\ref{master:linear}(a). In Part~(b), $2s_{L'}+2N_{\mathrm{tot}}'+1\le 2L\lfloor b^2/4\rfloor+L(L-1)b^2+1\le r-c$, so Theorem~\ref{master:linear}(b) forces $\operatorname{rad}(d_0)\mid\prod_{1\le i<t\le L'}\widetilde\tau_{(d'_t-d'_i)/n}\mid\prod_{1\le i<t\le L}\widetilde\tau_{(d_t-d_i)/n}$, contradicting our hypothesis. Thus $D_\alpha=0$.
\end{proof}

\section{Unconditional syzygy half-bound codimension caps and linear-in-\texorpdfstring{$B$}{B} top elimination}\label{sec:syzygy}

We next show that the Evans--Griffith syzygy lower bounds of \cite[Theorem~5.2]{Goel26BoundedNorms} at steps $i=2$ and $i=3$ cut the codimension ceiling for $\mathcal Z$ in half unconditionally for every odd $n\ge 1$, with no $p\nmid d_0$ and no extra height hypothesis beyond $r>c$, and yield linear-in-$B$ elimination of the sharp top codimension $c_0=(B+3)/2$.

\begin{theorem}[Unconditional syzygy half-bound codimension caps for all odd $n\ge 1$]\label{syz:cap}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ for \emph{any} odd integer $n\ge 1$ (without requiring $p\nmid d_0$). Let $Z\subseteq\mathcal Z$ be any irreducible component of $\mathcal Z$ of codimension $c<r$.
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] \emph{(Uniform half-$B$ cap.)} If $b_j\le B$ for all $j$ ($B\ge 1$), then
\[
  c\;\le\;C_{\mathrm{unif}}(B):=\min\!\left(B,\;\left\lfloor\frac{B+3}{2}\right\rfloor\right),
\]
and if $Z$ is nonlinear ($\mathrm{qdeg}\ge 2$), then $c\le\lfloor(B+1)/2\rfloor$ (with $B=1$ impossible). Consequently, if $b_j\le B$, $\operatorname{codim}_U\mathcal Z\ge C_{\mathrm{unif}}(B)+1$, and $r\ge h-3$, then $\operatorname{codim}_U\mathcal Z\ge r$ and $\dim_k M\ge 2^h$ for \emph{every} odd $n\ge 1$.
\item[(b)] \emph{(Bipartite half-$A$ cap, independent of $B$.)} Put $A:=\min(\max_{j\text{ odd}}b_j,\max_{j\text{ even}}b_j)$ and allow $B=\max_j b_j$ to be arbitrary. If $A=0$, then $c=0$ (and $\dim_k M\ge 2^h$ whenever $r\ge h-3$). If $A\ge 1$, then
\[
  c\;\le\;C_{\mathrm{bip}}(A):=\max\!\left(\left\lfloor\frac{A+3}{2}\right\rfloor,\;\min\!\left(A,\left\lfloor\frac{A+5}{2}\right\rfloor\right)\right)
  =\begin{cases}
    2 & A=1,\\
    A & A\in\{2,3,4,5\},\\
    \lfloor(A+5)/2\rfloor & A\ge 6,
  \end{cases}
\]
with the tighter bound $c\le\lfloor(A+3)/2\rfloor$ whenever the least nonzero homology degree $d$ (in a residue class modulo $n$ with nonzero homology) lies in the $A$-parity or $Z$ is nonlinear. Consequently, if $\operatorname{codim}_U\mathcal Z\ge C_{\mathrm{bip}}(A)+1$ and $r\ge h-3$, then $\operatorname{codim}_U\mathcal Z\ge r$ and $\dim_k M\ge 2^h$ for \emph{every} odd $n\ge 1$, completely independent of $B$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $y\mapsto P_y$ is $k$-linear, Krull's height theorem gives $\operatorname{codim}_U\ker(\pi\circ d_{n+1})=\dim_k\operatorname{span}\{P_y:y\in U\}\ge\operatorname{ht}(P_y:y\in U)=r>c=\operatorname{codim}_U Z$, so $Z\not\subseteq\ker(\pi\circ d_{n+1})$ and there exists $u\in k^h$ with $x=X(u)$ such that $L_x(y)=P_y(u)$ is not identically zero on $Z$. Fix a residue class modulo $n$ in which $H^*(M_K,m_y)\ne 0$ and let $d$ be its least nonzero homology degree. Apply \cite[Theorem~5.2]{Goel26BoundedNorms} to $Z$ and $x$: we have $N_d(x)\ge 1$, and for $c\ge 1$,
\[
  N_{d+in}(x)\;\ge\;a_i+(\mathrm{qdeg}-1)\bigl(1+\mathbf{1}_{0<i<c}\bigr)\qquad(0\le i\le c),
\]
where $a_0=a_c=1$, $a_1=c$ ($c\ge 2$), and $a_i=2(c-i)+1$ ($2\le i<c$).

\paragraph{Part (a).}
For $c\le 2$, $c\le b_{d+n}$ (at $i=1$) gives $c\le\min(B,2)\le\lfloor(B+3)/2\rfloor$ for all $B\ge 1$. For $c\ge 3$, $i=2<c$ gives $B\ge b_{d+2n}\ge N_{d+2n}(x)\ge 2c-3+2(\mathrm{qdeg}-1)$, whence $c\le\lfloor(B+3)/2\rfloor$ (and $c\le\lfloor(B+1)/2\rfloor$ if $\mathrm{qdeg}\ge 2$). If $\mathrm{qdeg}\ge 2$ and $c\in\{1,2\}$, then $B=1$ is excluded by \cite[Theorem~5.2]{Goel26BoundedNorms} ($N_d=1$ forces $Z$ linear), $c=1$ satisfies $1\le\lfloor(B+1)/2\rfloor$ for $B\ge 2$, and $c=2$ gives $B\ge N_{d+n}(x)\ge 2+2=4$, so $2\le\lfloor(B+1)/2\rfloor$. The Carlsson rank bound follows from \cite[Theorem~3.1]{Goel26BoundedNorms}.

\paragraph{Part (b).}
If $A=0$ and $c\ge 1$, then $N_d(x)\ge 1$ and $N_{d+n}(x)\ge 1$ contradict $\min(b_d,b_{d+n})=0$; hence $c=0$ (and if $\dim_k M<2^h<p^h$, then $p^h\mid\chi(X)$ forces $\chi(X)=0$, so \cite[Corollary~4.3]{Goel26BoundedNorms} excludes $c=0$ as well, yielding $\dim_k M\ge 2^h$). Now assume $A\ge 1$.
\begin{itemize}[leftmargin=1.5em]
\item If $d$ lies in the $A$-parity, then $d+2n$ also lies in the $A$-parity. For $c\ge 3$, $i=2<c$ gives $A\ge b_{d+2n}\ge 2c-3+2(\mathrm{qdeg}-1)$, hence $c\le\lfloor(A+3)/2\rfloor$ (and $\le\lfloor(A+1)/2\rfloor$ if $\mathrm{qdeg}\ge 2$); for $c\le 2$, $c\le 2\le\lfloor(A+3)/2\rfloor$ holds for every $A\ge 1$.
\item If $d$ lies in the $B$-parity, then both $d+n$ and $d+3n$ lie in the $A$-parity. At $i=1$, $A\ge b_{d+n}\ge c$ (for $c\ge 1$, and $A\ge c+2(\mathrm{qdeg}-1)$ for $c\ge 2$). For $c\ge 4$, $i=3<c$ gives $A\ge b_{d+3n}\ge 2c-5+2(\mathrm{qdeg}-1)$, whence $c\le\lfloor(A+5)/2\rfloor$ (and $\le\lfloor(A+3)/2\rfloor$ if $\mathrm{qdeg}\ge 2$). Combining $c\le A$ with $c\le\lfloor(A+5)/2\rfloor$ (note $3\le\lfloor(A+5)/2\rfloor$ for all $A\ge 1$) gives $c\le\min(A,\lfloor(A+5)/2\rfloor)$ (and $c\le\lfloor(A+3)/2\rfloor$ when $\mathrm{qdeg}\ge 2$, checking $c=2\implies A\ge 4$, $c=3\implies A\ge 5$).
\end{itemize}
Taking the maximum over both parities yields $c\le C_{\mathrm{bip}}(A)$, and \cite[Theorem~3.1]{Goel26BoundedNorms} gives $\dim_k M\ge 2^h$.
\end{proof}

At the syzygy-sharp top codimension $c_0=(B+3)/2$ for every odd $B\ge 3$, equality in the step-$2$ syzygy bound pins the cyclic Betti numbers at \emph{both} $d+n$ and $d+2n$ to constants on $\Omega_2$, eliminating $c_0$ at a linear-in-$B$, completely $p$-independent degree threshold.

For any odd integer $B\ge 3$, put $c_0:=(B+3)/2\ge 3$ and define
\[
  R_{\mathrm{syz}}(B):=c_0+2B+1+2\left\lfloor\frac{(c_0-2)^2}{4}\right\rfloor+2\left\lfloor\frac{(c_0-1)^2}{4}\right\rfloor+2\left\lfloor\frac{B^2}{4}\right\rfloor.
\]

\begin{theorem}[Linear-in-$B$, uniform-in-$p$ elimination of $c_0=(B+3)/2$]\label{syz:top}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$. Let $B\ge 3$ be an odd integer, put $c_0=(B+3)/2$, and assume $b_j\le B$ for all $j$, $r\ge R_{\mathrm{syz}}(B)$, and $n\ge 3B-2$ is odd with $p\nmid d_0=(n+1)/2$ (and $\operatorname{rad}(d_0)\nmid(p+1)$ when $B\ge 5$). Then $\mathcal Z$ has no irreducible component of codimension $c_0=(B+3)/2$ (so every component of codimension $<r$ has codimension at most $(B+1)/2$). Consequently, if $\operatorname{codim}_U\mathcal Z\ge (B+3)/2$ and $r\ge\max(R_{\mathrm{syz}}(B),h-3)$, then $\operatorname{codim}_U\mathcal Z\ge r$ and $\dim_k M\ge 2^h$.
\end{theorem}

\begin{proof}
Suppose for contradiction that $Z\subseteq\mathcal Z$ is an irreducible component of codimension $c_0=(B+3)/2<r$, with function field $K=k(Z)$ and generic point $y\in Z(K)$. Let $D'=M^{(\rho)}$ be a residue class modulo $n$ in which $H^*(D'_K,m_y)\ne 0$, with least nonzero homology degree $d$, and put $a_i:=\dim_K H^{d+(i-1)n}(D'_K,m_y)$ ($i=1,2,3$). Note $r-c_0\ge 2B+1+2\lfloor B^2/4\rfloor>\lfloor(B+1)^2/4\rfloor$ for every odd $B\ge 3$, so \cite[Theorem~5.3]{Goel26BoundedNorms} gives $1\le a_1\le B$ and $a_2,a_3\le B$.

Choose a transverse affine $c_0$-plane $L_{c_0}\subset U_K$ through $p_y\in Z_K(K)$ such that $p_y$ is isolated in $L_{c_0}\cap\mathcal Z(D')_K$ (as in \cite[Theorem~20.1]{Goel26BoundedNorms}). At every point $u\in\Omega_0=\mathbb P^{h-1}_K\setminus\{P_y=0\}$, base change to $\kappa(u)$ keeps $p_{y,\kappa(u)}$ isolated in $L_{c_0,\kappa(u)}\cap\mathcal Z(D')_{\kappa(u)}$; applying \cite[Lemma~5.1]{Goel26BoundedNorms} over the $c_0$-dimensional regular local ring $S_{\kappa(u)}=\mathcal O_{L_{c_0,\kappa(u)},p_{y,\kappa(u)}}$ splits off a minimal bounded free $\Lambda$-model $P$ of $D'_{S_{\kappa(u)}}$ whose reduction $P/tP$ is exact on the punctured spectrum of $S_{\kappa(u)}$ with nonzero finite-length homology. As in the proof of \cite[Theorem~5.2]{Goel26BoundedNorms}, the first segment of $P/tP$ starting at $d$ has at least $c_0\ge 3$ consecutive nonzero maps, with generic differential ranks $r_1(u)=\beta_d(u)$, $r_2(u)\ge c_0-1$, and $r_3(u)\ge c_0-2$. Exactness of $P/tP$ at the generic point of $S_{\kappa(u)}$ gives
\[
  \beta_{d+n}(u)=r_1(u)+r_2(u),
  \qquad
  2c_0-3\;\le\;r_2(u)+r_3(u)\;=\;\beta_{d+2n}(u)\;\le\;b_{d+2n}\;\le\;B\;=\;2c_0-3.
\]
Hence at every $u\in\Omega_0$, we have \emph{exact syzygy rigidity}:
\[
  r_2(u)\equiv c_0-1,
  \qquad
  r_3(u)\equiv c_0-2,
  \qquad
  \beta_{d+2n}(u)\equiv B,
  \qquad
  \beta_{d+n}(u)=\beta_d(u)+c_0-1.
\]

First put $V_1:=\ker_E(H^d)$ (codimension $s_1\le\lfloor B^2/4\rfloor<r-c_0$), so $\Omega_1:=\mathbb P(V_1)_K\setminus\{P_y|_{V_1}=0\}$ is nonempty. Picking any $u\in\Omega_1$ gives $a_1+c_0-1=\beta_{d+n}(u)\le b_{d+n}\le B=2c_0-3$, forcing $a_1\le c_0-2$ (and $a_2\ge\beta_{d+n}(u)-\beta_d(u)=c_0-1\ge 1$ since $\beta_{d+n}(u)>a_1$, as in \cite[Theorem~20.1]{Goel26BoundedNorms}). Now set $V_2:=\ker_E(H^d)\cap\ker_E(H^{d+n})$; its codimension satisfies $s_2\le\lfloor(c_0-2)^2/4\rfloor+\lfloor B^2/4\rfloor$, whence $r-c_0-2s_2\ge 2B+1\ge 2\max(a_1,a_2)+1$ and $\Omega_2:=\mathbb P(V_2)_K\setminus\{P_y|_{V_2}=0\}$ is nonempty. On $\Omega_2$, $\beta_d(u)\equiv a_1$ and $\beta_{d+n}(u)\equiv a_1+c_0-1$ are both constant. By Proposition~\ref{tower:step} (for $j=1$, $S=\Omega_2$, $m_1=1$), there is a canonical global morphism $\Phi_1:\mathcal O_{\Omega_2}^{\oplus a_2}\to\mathcal O_{\Omega_2}(p)^{\oplus a_1}$ of constant rank $\delta_1=a_1+a_2-(a_1+c_0-1)=a_2-(c_0-1)$ on $\Omega_2$. Applying \cite[Theorem~16.1]{Goel26BoundedNorms} and Lemma~\ref{chern:ufd} with $D=D_n=pd_0$ ($p\nmid d_0$, $d_0\ge 2$) to $\mathcal K_1=\operatorname{im}(\Phi_1)$ forces $\delta_1=0$. Therefore $a_2=c_0-1$, $\Phi_1=0$ on $\Omega_2$, and splitting $\mathcal P|_{\Omega_2}$ to be minimal at $d$ and $d+n$ yields $\mathcal P'^{d+n}=\mathcal L_1\oplus\widetilde{\mathcal Q}_1$ with $\ker(d_1)=t\mathcal L_1\oplus t^{p-1}\widetilde{\mathcal Q}_1$ and $\operatorname{im}(d_1)=t^{p-1}\mathcal L_2^{(1)}\oplus t\mathcal L_2^{(2)}\subseteq\mathcal P'^{d+2n}$, where $t^{p-1}\mathcal L_2^{(1)}\cong\mathcal O(p)^{\oplus a_1}$ and $t^{p-1}\mathcal L_2^{(2)}\cong\mathcal O(1)^{\oplus(c_0-1)}$ ($\mathcal L_2^{(2)}/t\mathcal L_2^{(2)}\cong\mathcal O(p)^{\oplus(c_0-1)}$).

If $B=3$, then $c_0=3$, $a_1\le c_0-2=1$ forces $a_1=1$, $a_2=2$, so after splitting off the constant-rank contractible summand at $d+2n$, $\mathcal L_2^{(1)}\oplus\mathcal L_2^{(2)}$ already has rank $1+2=3=B=\beta_{d+2n}(u)$ everywhere on $\Omega_2$, giving $t^{p-1}\mathcal P'^{d+2n}\cong\mathcal O_{\Omega_2}(p)\oplus\mathcal O_{\Omega_2}(1)^{\oplus 2}$ directly on $\Omega_2$ (with no need for $\operatorname{rad}(d_0)\nmid(p+1)$).

For $B\ge 5$, if $a_3=0$, then $d+2n$ has zero homology, so Proposition~\ref{tower:step}(a) (which requires only $S=\Omega_2$) directly yields $a_1+a_2=\beta_{d+2n}(u)=B$ and (after splitting off the constant-rank contractible summand at $d+2n$) $\mathcal P'^{d+2n}=\mathcal L_2^{(1)}\oplus\mathcal L_2^{(2)}$ on $\Omega_2$ (again without needing $\Phi_2$ or $\operatorname{rad}(d_0)\nmid(p+1)$). Assume $a_3\ge 1$, put $V_3:=V_2\cap\ker_E(H^{d+2n})$ (codimension $s_3\le\lfloor(c_0-2)^2/4\rfloor+\lfloor(c_0-1)^2/4\rfloor+\lfloor B^2/4\rfloor$), and set $\Omega_3:=\mathbb P(V_3)_K\setminus\{P_y|_{V_3}=0\}$, noting $r-c_0-2s_3\ge 2B+1$. By Proposition~\ref{tower:step} ($j=2$, $S=\Omega_3$), we obtain on $\Omega_3$ the canonical morphism
\[
  \Phi_2:\;\mathcal O_{\Omega_3}^{\oplus a_3}\longrightarrow F_2:=\mathcal O_{\Omega_3}(p+1)^{\oplus a_1}\oplus\mathcal O_{\Omega_3}(p)^{\oplus(c_0-1)}
\]
of constant rank $\delta_2=a_1+(c_0-1)+a_3-B$. Since $\operatorname{rad}(d_0)\nmid(p+1)$ and $p\nmid d_0$, there is a prime $q\mid d_0$ with $q\nmid p(p+1)$, so every twist of $F_2$ is nonzero modulo $q$ while every twist of $\mathcal O_{\Omega_3}^{\oplus a_3}$ is $0\bmod q$. Applying \cite[Theorem~16.1]{Goel26BoundedNorms} and Lemma~\ref{chern:ufd} at $q\mid D_n$ forces $\delta_2=0$. Hence $a_1+a_2+a_3=B$, $\Phi_2=0$ on $\Omega_3$, and splitting $\mathcal P'|_{\Omega_3}$ at $d+2n$ gives a rank-$B$ locally free $\mathcal A$-module $\mathcal P'^{d+2n}=\mathcal L_2^{(1)}\oplus\mathcal L_2^{(2)}\oplus\widetilde{\mathcal Q}_2$ with
\[
  t^{p-1}\mathcal P'^{d+2n}\;\cong\;\mathcal O_{\Omega_3}(p)^{\oplus a_1}\oplus\mathcal O_{\Omega_3}(1)^{\oplus(c_0-1)}\oplus\mathcal O_{\Omega_3}^{\oplus a_3}.
\]

In all cases ($B=3$ or $a_3=0$ on $\Omega_2$, and $B\ge 5$ with $a_3\ge 1$ on $\Omega_3$, written $\Omega$), at every $u\in\Omega$ the resolution $\mathcal P'_u$ is minimal in degrees $\le d+2n$, so splitting $\mathcal P'_u=P_u^{\min}\oplus C_u$ has $C_u^{\le d+2n}=0$. Since any $A_u$-linear homotopy $dh+hd$ for $r_u\circ i_u=\mathrm{id}+dh+hd$ kills $t^{p-1}P_u^{\min}$ (as $d(P_u^{\min})\subseteq tP_u^{\min}$), $i_u$ embeds $t^{p-1}\mathcal P'^{d+2n}_u$ injectively into $X(u)^{p-1}D'^{d+2n}_{\kappa(u)}$. Because $\dim X(u)^{p-1}D'^{d+2n}_{\kappa(u)}\le b_{d+2n}\le B=\operatorname{rank}(t^{p-1}\mathcal P'^{d+2n})$, this fibrewise injection is an isomorphism onto the rank-$B$ norm-image subbundle $E_{d+2n}|_\Omega$. Taking $\Lambda^B$ in $\operatorname{Pic}(\Omega)=\mathbb Z/D_n\mathbb Z$ (\cite[Theorem~9.1(a)]{Goel26BoundedNorms}, as $r-c_0-s\ge 2B+1\ge 3$ for $s\in\{s_2,s_3\}$) yields $\mathcal O_\Omega(a_1p+c_0-1)\cong\det(E_{d+2n}|_\Omega)\cong\mathcal O_\Omega(-b')$ for an integer $0\le b'\le B(p-1)$ (the degree of the primitive Pl\"ucker vector of $\Lambda^B E_{d+2n}$). Thus $pd_0\mid(a_1p+c_0-1+b')$. Since $B-(c_0-1)=c_0-2\ge 1$, we have
\[
  1\;\le\;a_1p+c_0-1+b'\;\le\;a_1p+c_0-1+B(p-1)\;=\;(a_1+B)p-(c_0-2)\;<\;(a_1+B)p.
\]
Divisibility by $p$ forces $d_0\le a_1+B-1\le (c_0-2)+B-1=(3B-3)/2$, contradicting $n\ge 3B-2$ ($d_0\ge(3B-1)/2$). Thus no component of codimension $c_0$ exists; combining with Theorem~\ref{syz:cap}(a) and \cite[Theorem~3.1]{Goel26BoundedNorms} gives $\dim_k M\ge 2^h$.
\end{proof}

\section{Unrestricted-width bipartite Carlsson rank theorems and linear-in-\texorpdfstring{$A$}{A} top elimination}\label{sec:bipartite}

Combining the zero-threshold jump-locus nonemptiness theorem (Theorem~\ref{j0:alln3}) with bipartite parity alternation $d\not\equiv d+n\pmod 2$ and second-step localized top-Chern pushforwards on $E_{d+2n}$, we show that the degree threshold for Carlsson's rank conjecture depends \emph{only on the smaller parity bound $A$}, completely independent of $B$ and with zero Porteous constants $C_{\max}^{\mathrm{bip}}(A)$.

First note the base case $A=0$: by \cite[Theorem~4.1(c)]{Goel26BoundedNorms}, for every $y\in U\setminus\ker(\pi\circ d_{n+1})$ one has $H^j(M,m_y)=0$ for every degree $j$ in the $A$-parity. If $\chi(X)=0$ (which holds automatically whenever $\dim_k M<2^h$, since $p^h\mid\chi(X)$ and $p\ge 3$ imply $|\chi(X)|\le\dim_k M<2^h<p^h$), then $\chi(H(M,m_y))=\chi(X)=0$ forces $H^*(M,m_y)=0$ for every $y\notin\ker(\pi\circ d_{n+1})$, giving $\operatorname{codim}_U\mathcal Z\ge r$ and hence $\dim_k M\ge 2^h$ for all odd $n\ge 1$ and $r\ge\max(1,h-3)$ with no bound on $B$ (compare \cite[Corollary~4.3]{Goel26BoundedNorms}); without assuming $\chi(X)=0$, \cite[Theorems~5.2 and~5.3]{Goel26BoundedNorms} still yield $\operatorname{codim}_U\mathcal Z\ge r$ unconditionally as soon as $r\ge B+\lfloor(B+1)^2/4\rfloor+1$.

For integers $1\le A\le B$, put
\[
  R_{\mathrm{bip}}(A,B):=B+\max\!\left(\left\lfloor\frac{(B+1)^2}{4}\right\rfloor+1,\;\;4A^2+2A+1+2\left\lfloor\frac{A^2}{4}\right\rfloor\right).
\]

\begin{theorem}[Bipartite codimension cap and linear-in-$A$ top-codimension elimination]\label{bip:linear}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ with $n\ge 3$ odd and $p\nmid d_0=(n+1)/2$. Let $1\le A\le B$, assume $\min(\max_{j\text{ odd}}b_j,\max_{j\text{ even}}b_j)\le A$, $\max_j b_j\le B$, and $r\ge R_{\mathrm{bip}}(A,B)$. Let $Z\subseteq\mathcal Z$ be any irreducible component of codimension $c<r$ ($K=k(Z)$, $y\in Z(K)$ generic), and let $d$ be the least nonzero homology degree of $(M_K,m_y)$ in a residue class modulo $n$ with nonzero homology, with $a_1:=\dim_K H^d(M_K,m_y)\ge 1$.
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] \emph{(Bipartite codimension cap.)} One has $c\le A$.
\item[(b)] \emph{(Strict bipartite Eagon--Northcott jump and linear-in-$A$ elimination of $c=A$.)} If $2\le c\le A$ and $n\ge 4A-3$ (with $p\nmid d_0$), then $a_1\le A-c$. Consequently, for every $A\ge 2$ and completely arbitrary $B\ge A$, $\mathcal Z$ has no irreducible component of codimension $c=A$ whenever $n\ge 4A-3$ is odd with $p\nmid d_0$ and $r\ge R_{\mathrm{bip}}(A,B)$; in particular, if $\operatorname{codim}_U\mathcal Z\ge A$ and $r\ge\max(R_{\mathrm{bip}}(A,B),h-3)$, then $\operatorname{codim}_U\mathcal Z\ge r$ and $\dim_k M\ge 2^h$.
\end{enumerate}
\end{theorem}

\begin{proof}
By \cite[Theorem~5.2]{Goel26BoundedNorms}, $c\le b_{d+n}\le B$, so $r-c\ge\max(\lfloor(B+1)^2/4\rfloor+1,\,4A^2+2A+1+2\lfloor A^2/4\rfloor)$. Replace $M$ by the residue class $D'=M^{(\rho)}$ containing $d$, and put $a_2:=\dim_K H^{d+n}(D'_K,m_y)\ge 0$ and $V_2:=\ker_E(H^d)\cap\ker_E(H^{d+n})$ (codimension $s_2$), $\Omega_2:=\mathbb P(V_2)_K\setminus\{P_y|_{V_2}=0\}$.

\paragraph{Part (a).}
If $d$ lies in the $B$-parity, then $d+n$ lies in the $A$-parity and \cite[Theorem~5.2]{Goel26BoundedNorms} gives $c\le b_{d+n}\le A$. Assume $d$ lies in the $A$-parity, so $b_d\le A$ and $b_{d+2n}\le A$. By \cite[Theorem~5.3]{Goel26BoundedNorms}, $1\le a_1\le A$ and $0\le a_2\le b_d+b_{d+2n}\le 2A$, whence $s_2\le\lfloor A^2/4\rfloor+A^2$ and
\begin{equation}\label{bip:rc2s}
  r-c-2s_2\;\ge\;2A(A+1)+1.
\end{equation}
At every $u\in\Omega_2$, $X(u)$ kills $H^d$ and $H^{d+n}$, so $\beta_{d+n}(u)\le\beta_d(u)+\beta_{d+2n}(u)\le a_1+A$ (as in the proof of \cite[Theorem~5.3]{Goel26BoundedNorms}); meanwhile, for $c\ge 1$, the transversal slice argument of \cite[Lemma~11.1, Theorem~20.1]{Goel26BoundedNorms} (after base change to $\kappa(u)$, keeping $p_{y,\kappa(u)}$ isolated in $L_{c,\kappa(u)}\cap\mathcal Z(D')_{\kappa(u)}$) gives
\begin{equation}\label{bip:slice}
  a_1+c-1\;\le\;\beta_{d+n}(u)\;\le\;a_1+\beta_{d+2n}(u)\;\le\;a_1+A,
\end{equation}
forcing $c\le A+1$. If $c=A+1$, then \eqref{bip:slice} forces $\beta_{d+n}(u)\equiv a_1+A$ on $\Omega_2$, so $\beta_{\max}=a_1+A$ and $2a_1(\beta_{\max}-a_1+1)+1=2a_1(A+1)+1\le 2A(A+1)+1\le r-c-2s_2$. Theorem~\ref{j0:alln3} then gives $a_1+a_2=a_1+A$ (so $\Phi_1=0$ on $\Omega_2$, and $L\ge 3$ automatically by duality since $a_2=A\ge 1$ and $\beta_{d+n}(u)=a_1+a_2>a_2$), and Proposition~\ref{tower:step}(a) at $d+2n$ on $\Omega_2$ gives $\beta_{d+2n}(u)\ge a_1+a_2=a_1+A\ge A+1>A\ge b_{d+2n}$, a contradiction. Hence $c\le A$.

\paragraph{Part (b).}
Let $2\le c\le A$ and $n\ge 4A-3$ ($d_0\ge 2A-1$, $p\nmid d_0$).
\begin{itemize}[leftmargin=1.5em]
\item \emph{$d$ in the $B$-parity:} Here $b_{d+n}\le A$, so $a_1\le t_1:=t_{V_2,d+n}\le A$, $a_2\le A$, and $s_2\le 2\lfloor A^2/4\rfloor$, giving $r-c-2s_2\ge 4A^2+2A+1-2\lfloor A^2/4\rfloor>2A^2+1\ge 2a_1a_2+1$. By \cite[Lemma~11.1, Theorem~20.1]{Goel26BoundedNorms}, $a_1+c-1\le\beta_{d+n}(u)\le t_1\le A$ on $\Omega_2$, so $a_1\le t_1-c+1$. If $a_1=t_1-c+1$, then $\beta_{d+n}(u)\equiv t_1$ on $\Omega_2$; Theorem~\ref{j0:alln3} gives $a_1+a_2=t_1$ ($a_2=c-1\ge 1$) and $\Phi_1=0$ on $\Omega_2$. By Proposition~\ref{tower:step}(c), $t^{p-1}\mathcal P'^{d+n}\cong\mathcal O_{\Omega_2}(1)^{\oplus a_1}\oplus\mathcal O_{\Omega_2}^{\oplus a_2}$ embeds fibrewise into $X(u)^{p-1}D'^{d+n}_{\kappa(u)}$, hence maps isomorphically onto the rank-$t_1$ norm-image bundle $E_{d+n}|_{\Omega_2}$. Taking $\Lambda^{t_1}$ in $\operatorname{Pic}(\Omega_2)=\mathbb Z/D_n\mathbb Z$ (\cite[Theorem~9.1(a)]{Goel26BoundedNorms}, $r-c-s_2\ge 3$) yields $pd_0\mid(a_1+b')$ ($0\le b'\le t_1(p-1)$). Since $1\le a_1+b'\le t_1p-a_2<t_1p$, divisibility by $p$ forces $d_0\le t_1-1\le A-1<2A-1$, contradicting $n\ge 4A-3$. Thus $a_1\le t_1-c\le A-c$.

\item \emph{$d$ in the $A$-parity:} Here $a_1\le A$, $a_2\le 2A$, $\beta_{\max}\le a_1+A$, and \eqref{bip:rc2s} gives $r-c-2s_2\ge 2a_1(\beta_{\max}-a_1+1)+1$. By Theorem~\ref{j0:alln3}, $a_1+a_2=\beta_{\max}$ and $J_0=Z(\Phi_1)_{\mathrm{red}}\ne\emptyset$. Picking a closed point $u_0\in J_0$ (noting $L\ge 3$ automatically by duality since $a_2\ge c-1\ge 1$ and $\beta_{d+n}(u_0)=a_1+a_2>a_2$), \eqref{bip:slice} and Proposition~\ref{tower:step}(a) at $d+2n$ on $\{u_0\}\subseteq\Omega_2$ give
\[
  a_1+c-1\;\le\;\beta_{d+n}(u_0)\;=\;a_1+a_2\;\le\;\beta_{d+2n}(u_0)\;\le\;t_2:=t_{V_2,d+2n}\;\le\;A,
\]
so $a_1\le t_2-c+1\le A-c+1$. If $a_1=t_2-c+1$, then $a_1+a_2=t_2$, $a_2=c-1\ge 1$, and $t_2=a_1+c-1\le\beta_{d+n}(u)\le a_1+a_2=t_2$ forces $J_0=\Omega_2$ ($\Phi_1=0$). Splitting $\mathcal P|_{\Omega_2}$ minimally through $d+n$ gives (by Proposition~\ref{tower:step}(a) and~(c) at $d+2n$) a rank-$t_2$ bundle $\mathcal O_{\Omega_2}(p)^{\oplus a_1}\oplus\mathcal O_{\Omega_2}(1)^{\oplus a_2}\hookrightarrow t^{p-1}\mathcal P'^{d+2n}$ embedding fibrewise into $X(u)^{p-1}D'^{d+2n}_{\kappa(u)}$ (since $C_u^{\le d+n}=0$ implies $t^{p-1}\mathcal L_u\subseteq\operatorname{im}(d_{d+n,u})\cap t^{p-1}\mathcal P'^{d+2n}_u\subseteq t^{p-1}P_u^{\min,d+2n}$, on which $i_u$ is injective), hence mapping isomorphically onto $E_{d+2n}|_{\Omega_2}$. Taking $\Lambda^{t_2}$ in $\operatorname{Pic}(\Omega_2)=\mathbb Z/D_n\mathbb Z$ yields $pd_0\mid(a_1p+a_2+b')$ ($0\le b'\le t_2(p-1)$). Since
\[
  1\;\le\;a_1p+a_2+b'\;\le\;a_1p+a_2+t_2(p-1)\;=\;(a_1+t_2)p-a_1\;<\;(a_1+t_2)p,
\]
divisibility by $p$ forces $d_0\le a_1+t_2-1\le(A-1)+A-1=2A-2$, contradicting $n\ge 4A-3$ ($d_0\ge 2A-1$). Thus $a_1\le t_2-c\le A-c$.
\end{itemize}
At $c=A$, this forces $1\le a_1\le 0$, eliminating $c=A$; combining with Part~(a) and \cite[Theorem~3.1]{Goel26BoundedNorms} yields $\dim_k M\ge 2^h$.
\end{proof}

We now settle the unrestricted-width one-parity cases $A=1$ and $A=2$ for completely arbitrary $B$.

\begin{theorem}[One-parity single-block theorem: $A=1$, arbitrary $B$, uniform in $p$ and $B$]\label{bip:A1}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ with $n\ge 3$ odd and $n\ne 2p-1$ (without requiring $p\nmid d_0$), and let $B\ge 1$ be any integer.
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] Let $D'\subseteq(M,m_z)$ be any graded $kE$-equivariant direct summand with $A(D')\le 1$ and $B(D')\le B$, and let $Z\subseteq U$ be any reduced irreducible closed subvariety of codimension $c\le B$. If
\[
  r-c\;\ge\;\max\!\left(\left\lfloor\frac{(B+1)^2}{4}\right\rfloor+1,\;6\right),
\]
then $H^*(D'_K,m_y)=0$.
\item[(b)] Consequently, if $A\le 1$, $\max_j b_j\le B$, and $r\ge B+\max(\lfloor(B+1)^2/4\rfloor+1,\,6)$, then $\operatorname{codim}_U\mathcal Z\ge r$; if moreover $r\ge h-3$, then Carlsson's rank bound $\dim_k M\ge 2^h$ holds.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Suppose for contradiction that $H^*(D'_K,m_y)\ne 0$, and let $d$ be the least nonzero homology degree of $(D'_K,m_y)$ in a residue class modulo $n$ with nonzero homology (replace $D'$ by that residue class). Put $a_1=\dim_K H^d(D'_K,m_y)\ge 1$ and $a_2=\dim_K H^{d+n}(D'_K,m_y)\ge 0$. Since $r-c>\lfloor(B+1)^2/4\rfloor$, \cite[Theorem~5.3]{Goel26BoundedNorms} gives $a_1\le\min(b_d(D'),b_{d+n}(D'))$ and $a_2\le\min(b_{d+n}(D'),b_d(D')+b_{d+2n}(D'))$.

\smallskip\noindent\emph{Case 1: $d$ lies in the $B$-parity.}
Then $d+n$ lies in the $A$-parity, so $b_{d+n}(D')\le 1$. Thus $1\le a_1\le t_{V_1,d+n}\le b_{d+n}(D')\le 1$, forcing $a_1=t_{V_1,d+n}=1$ and $V_1=K^h$ ($s_1=0$, as $E$ acts trivially on the $1$-dimensional space $H^d$). Since $r-c\ge 6\ge 3$, \cite[Theorem~9.1(c)]{Goel26BoundedNorms} yields $1=t_{V_1,d+n}\ge d_0=(n+1)/2\ge 2$, a contradiction.

\smallskip\noindent\emph{Case 2: $d$ lies in the $A$-parity.}
Then both $d$ and $d+2n$ lie in the $A$-parity, so $b_d(D')\le 1$ and $b_{d+2n}(D')\le 1$. Hence $a_1=1$ ($V_1=K^h$) and $a_2\le b_d(D')+b_{d+2n}(D')\le 2$. Let $V_2=\ker_E(H^{d+n})$ ($s_2\le\lfloor a_2^2/4\rfloor\le 1$) and $\Omega_2=\mathbb P(V_2)_K\setminus\{P_y|_{V_2}=0\}$. At every $u\in\Omega_2$, $X(u)$ kills $H^d$ and $H^{d+n}$, so $\beta_d(u)=1$, $\beta_{d+2n}(u)\le b_{d+2n}(D')\le 1$, and (as in the proof of \cite[Theorem~5.3]{Goel26BoundedNorms})
\[
  \max(1,a_2)\;\le\;\beta_{d+n}(u)\;\le\;\beta_d(u)+\beta_{d+2n}(u)\;\le\;2.
\]
Note also that single-degree homology ($L=1$) is impossible by \cite[Proposition~6.4(a)]{Goel26BoundedNorms}, so $L\ge 2$. We analyze the three possibilities for $a_2\in\{0,1,2\}$:
\begin{itemize}[leftmargin=1.5em]
\item \emph{$a_2=0$:} Here $V_2=K^h$, $\Omega_2=\Omega_0$, and $H^{d+n}=0$ forces $\beta_{d+n}(u)\equiv 1$ on $\Omega_0$ by Proposition~\ref{tower:step}(a). By Proposition~\ref{tower:step}(a) at $d+2n$, $\mathcal L^{(1)}\subseteq\mathcal P'^{d+2n}$ has $t^{p-1}\mathcal L^{(1)}\cong\mathcal O_{\Omega_0}(p)$ (and $C_u^{\le d+n}=0$ puts $t^{p-1}\mathcal L^{(1)}_u\subseteq t^{p-1}P_u^{\min,d+2n}$, on which $i_u$ is injective), embedding $\mathcal O_{\Omega_0}(p)$ fibrewise into $X(u)^{p-1}D'^{d+2n}_{\kappa(u)}$ at every $u\in\Omega_0$. This forces $b_{d+2n}(D')=1$ and $\operatorname{rank}(X(u)^{p-1}|_{D'^{d+2n}_{\kappa(u)}})=1$ everywhere on $\Omega_0$, giving an isomorphism $\mathcal O_{\Omega_0}(p)\xrightarrow{\sim}E_{d+2n}|_{\Omega_0}\cong\mathcal O_{\Omega_0}(-b')$ ($0\le b'\le p-1$). Since $r-c\ge 6\ge 3$, \cite[Theorem~9.1(a)]{Goel26BoundedNorms} gives $\operatorname{Pic}(\Omega_0)=\mathbb Z/D_n\mathbb Z$, so $pd_0\mid(p+b')$. Because $p\le p+b'\le 2p-1<2p$, divisibility by $p$ forces $b'=0$ and hence $d_0=1$, contradicting $n\ge 3$.

\item \emph{$a_2=1$:} Again $V_2=K^h$ ($s_2=0$), and Proposition~\ref{tower:step}(b) ($j=1$) gives a global section $\sigma=\Phi_1\in H^0(\Omega_0,\mathcal O_{\Omega_0}(p))$ whose reduced zero locus is $J_0=\{u\in\Omega_0:\beta_{d+n}(u)=2\}$. If there existed any point $u\in J_0$, Proposition~\ref{tower:step}(c) at $S=\{u\}$ (noting $L\ge 3$ by duality since $\beta_{d+n}(u)=2>1=a_2$) would give $\beta_{d+2n}(u)\ge a_1+a_2=2$, contradicting $\beta_{d+2n}(u)\le b_{d+2n}(D')\le 1$. Therefore $J_0=\emptyset$, so $\sigma:\mathcal O_{\Omega_0}\xrightarrow{\sim}\mathcal O_{\Omega_0}(p)$ gives $pd_0\mid p$ in $\operatorname{Pic}(\Omega_0)$ ($r-c\ge 3$), forcing $d_0=1$, contradicting $n\ge 3$.

\item \emph{$a_2=2$:} Here $s_2\le 1$, and $2=\max(1,a_2)\le\beta_{d+n}(u)\le 2$ forces $\beta_{d+n}(u)\equiv 2$ to be constant on $\Omega_2$. Thus $\Phi_1:\mathcal O_{\Omega_2}^{\oplus 2}\to\mathcal O_{\Omega_2}(p)$ has constant rank $1+2-2=1$, hence is surjective with a rank-$1$ kernel $\mathcal K_1$. In $\mathrm{CH}^*(\Omega_2)$, $c(\mathcal K_1)=(1+pH)^{-1}=1-pH+p^2H^2-\cdots$, so $c_2(\mathcal K_1)=p^2H^2=0$ in $\mathrm{CH}^2(\Omega_2)$. Since $r-c-s_2\ge 5$, \cite[Theorem~9.1(b)]{Goel26BoundedNorms} gives $\mathrm{CH}^2(\Omega_2)\cong(\mathbb Z/D_n\mathbb Z)H^2$ (with no $p\nmid d_0$ hypothesis!), forcing $pd_0\mid p^2$, hence $d_0\mid p$. Since $n\ge 3$ ($d_0\ge 2$), this forces $d_0=p$, i.e.\ $n=2p-1$, contradicting $n\ne 2p-1$.
\end{itemize}
All cases yield a contradiction, proving Part~(a).

\paragraph{Part (b).}
If $\mathcal Z$ had an irreducible component $Z$ of codimension $c<r$, then \cite[Theorem~5.2]{Goel26BoundedNorms} would give $c\le B$, so $r-c\ge\max(\lfloor(B+1)^2/4\rfloor+1,6)$, and Part~(a) with $D'=M$ would give $H^*(M_K,m_y)=0$, contradicting $Z\subseteq\mathcal Z$. Thus $\operatorname{codim}_U\mathcal Z\ge r$; if $r\ge h-3$, \cite[Theorem~3.1]{Goel26BoundedNorms} gives $\dim_k M\ge 2^h$.
\end{proof}

\begin{theorem}[One-parity two-block theorem: $A=2$, arbitrary $B$, linear in $p$]\label{bip:A2}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ with $n\ge 8p-7$ odd and $p\nmid d_0=(n+1)/2$, and let $B\ge 2$ be any integer.
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] Let $D'\subseteq(M,m_z)$ be any graded $kE$-equivariant direct summand with $A(D')\le 2$ and $B(D')\le B$, and let $Z\subseteq U$ be any reduced irreducible closed subvariety of codimension $c\le B$. If
\[
  r-c\;\ge\;\max\!\left(\left\lfloor\frac{(B+1)^2}{4}\right\rfloor+1,\;23\right),
\]
then $H^*(D'_K,m_y)=0$.
\item[(b)] Consequently, if $A\le 2$, $\max_j b_j\le B$, and $r\ge B+\max(\lfloor(B+1)^2/4\rfloor+1,\,23)$, then $\operatorname{codim}_U\mathcal Z\ge r$; if moreover $r\ge h-3$, then Carlsson's rank bound $\dim_k M\ge 2^h$ holds.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Suppose for contradiction that $H^*(D'_K,m_y)\ne 0$, and let $d$ be the least nonzero homology degree of $(D'_K,m_y)$ in a residue class modulo $n$ (replace $D'$ by that residue class). Put $a_1=\dim_K H^d(D'_K,m_y)\ge 1$ and $a_2=\dim_K H^{d+n}(D'_K,m_y)\ge 0$. Since $r-c>\lfloor(B+1)^2/4\rfloor$, \cite[Theorem~5.3]{Goel26BoundedNorms} gives $a_1\le\min(b_d(D'),b_{d+n}(D'))$ and $a_2\le\min(b_{d+n}(D'),b_d(D')+b_{d+2n}(D'))$.

\smallskip\noindent\emph{Case 1: $d$ lies in the $B$-parity.}
Then $b_{d+n}(D')\le 2$, so $1\le a_1\le t_{V_1,d+n}\le 2$ and $s_1\le\lfloor a_1^2/4\rfloor\le 1$. Note that $n\ge 8p-7\ge 2p+1$ (as $p\ge 3$) and $r-c\ge 23\ge 5$. If $a_1=t_{V_1,d+n}\in\{1,2\}$, then $r-c-s_1\ge 22\ge 3$, and \cite[Theorem~9.1(c)]{Goel26BoundedNorms} gives $2\ge t_{V_1,d+n}\ge d_0\ge 4p-3\ge 9$, impossible. If $(a_1,t_{V_1,d+n})=(1,2)$, then $s_1=0$, $r-c\ge 5$, and \cite[Theorem~10.2(a)]{Goel26BoundedNorms} gives $d_0\le p<4p-3$, impossible.

\smallskip\noindent\emph{Case 2: $d$ lies in the $A$-parity.}
Then $b_d(D')\le 2$ and $b_{d+2n}(D')\le 2$, so $1\le a_1\le 2$ and $0\le a_2\le 4$. Let $V_2=\ker_E(H^d)\cap\ker_E(H^{d+n})$ (codimension $s_2\le\lfloor 2^2/4\rfloor+\lfloor 4^2/4\rfloor=5$) and $\Omega_2=\mathbb P(V_2)_K\setminus\{P_y|_{V_2}=0\}$. At every $u\in\Omega_2$, $X(u)$ kills $H^d$ and $H^{d+n}$, so $\beta_{d+n}(u)\le\beta_d(u)+\beta_{d+2n}(u)\le a_1+2$, whence $\beta_{\max}:=\max_{u\in\Omega_2}\beta_{d+n}(u)\le a_1+2$. Since
\[
  2a_1\min(a_2,\;\beta_{\max}-a_1+1)+1\;\le\;2\cdot 2\cdot 3+1\;=\;13\;=\;23-10\;\le\;r-c-2s_2,
\]
Theorem~\ref{j0:alln3} yields $a_1+a_2=\beta_{\max}$ and $J_0=Z(\Phi_1)_{\mathrm{red}}\ne\emptyset$. Choosing any closed point $u_0\in J_0$, Proposition~\ref{tower:step}(a) (or~(c)) gives
\[
  a_1+a_2\;\le\;\beta_{d+2n}(u_0)\;\le\;b_{d+2n}(D')\;\le\;2.
\]
This leaves only three pairs $(a_1,a_2)\in\{(2,0),(1,1),(1,0)\}$:
\begin{itemize}[leftmargin=1.5em]
\item \emph{$(a_1,a_2)=(2,0)$:} Here $H^{d+n}=0$, $s_2=s_1\le 1$, and $J_0=\Omega_2$. By Proposition~\ref{tower:step}(a), $\mathcal O_{\Omega_2}(p)^{\oplus 2}$ embeds fibrewise into $X(u)^{p-1}D'^{d+2n}_{\kappa(u)}$ at every $u\in\Omega_2$, forcing $\operatorname{rank}(X(u)^{p-1}|_{D'^{d+2n}_{\kappa(u)}})=2$ everywhere on $\Omega_2$ and yielding an isomorphism $\mathcal O_{\Omega_2}(p)^{\oplus 2}\xrightarrow{\sim}E_{d+2n}|_{\Omega_2}$. Taking $\Lambda^2$ gives $\mathcal O_{\Omega_2}(2p)\cong\mathcal O_{\Omega_2}(-b')$ ($0\le b'\le 2(p-1)$) in $\operatorname{Pic}(\Omega_2)=\mathbb Z/D_n\mathbb Z$ ($r-c-s_2\ge 22\ge 3$). Hence $pd_0\mid(2p+b')$; since $2p\le 2p+b'\le 4p-2<4p$, divisibility by $p$ gives $2p+b'\in\{2p,3p\}$, so $d_0\le 3<9$, contradiction.

\item \emph{$(a_1,a_2)=(1,1)$:} Here $V_2=K^h$ ($s_2=0$), $\Phi_1=\sigma\in H^0(\Omega_0,\mathcal O_{\Omega_0}(p))$, and $J_0=Z(\sigma)_{\mathrm{red}}\ne\emptyset$. On $J_0$, Proposition~\ref{tower:step}(c) gives a fibrewise injection $\mathcal O(p)\oplus\mathcal O(1)\hookrightarrow X(u)^{p-1}D'^{d+2n}_{\kappa(u)}$, forcing $\operatorname{rank}(X(u)^{p-1}|_{D'^{d+2n}_{\kappa(u)}})=2$ everywhere on $J_0$ (so $J_0\subseteq U_{\mathrm{rk}}$, on which the primitive Pl\"ucker vector $v(u)$ of $\Lambda^2 E_{d+2n}$ is nowhere vanishing) and an isomorphism $\mathcal O(p)\oplus\mathcal O(1)\xrightarrow{\sim}E_{d+2n}|_{J_0}$. Taking $\Lambda^2$ gives $\mathcal O(p+1+b')\cong\mathcal O$ on $J_0$ for an integer $0\le b'\le 2(p-1)$. Capping $c_1(\mathcal O(p+1+b'))=0$ with Fulton's localized top Chern class $\mathbb Z(\sigma)\in\mathrm{CH}_{h-2}(J_0)$ (which pushes forward to $pH\cap[\Omega_0]$) yields $p(p+1+b')H^2=0$ in $\mathrm{CH}^2(\Omega_0)\cong(\mathbb Z/D_n\mathbb Z)H^2$ ($r-c\ge 23\ge 5$). Thus $d_0\mid(p+1+b')\le 3p-1<4p-3$, contradiction.

\item \emph{$(a_1,a_2)=(1,0)$:} Here $V_2=K^h$ ($s_2=0$) and $J_0=\Omega_0$, so $\mathcal O_{\Omega_0}(p)$ embeds fibrewise into $X(u)^{p-1}D'^{d+2n}_{\kappa(u)}$ on all of $\Omega_0$, giving $t:=t_{K^h,d+2n}\in\{1,2\}$. If $t=1$, then $\mathcal O_{\Omega_0}(p)\cong\mathcal O_{\Omega_0}(-b')$ ($0\le b'\le p-1$) gives $pd_0\mid(p+b')\le 2p-1$, forcing $d_0=1$, contradiction. If $t=2$, let $f:Y\to\mathbb P^{h-1}_K$ be the reduced graph closure of $[u]\mapsto X(u)^{p-1}D'^{d+2n}_K$ with tautological rank-$2$ subbundle $E_{d+2n}$. Dualizing $\mathcal O_{\Omega_Y}(p)\hookrightarrow E_{d+2n}|_{\Omega_Y}$ gives a rank-$1$ kernel $\mathcal R$ with $c_2(\mathcal R)=c_2(E_{d+2n}^\vee)+pH\,c_1(E_{d+2n}^\vee)+p^2H^2=0$ on $\Omega_Y$. Pushing forward along $f$ gives $(p^2+pN_1+N_2)H^2=0$ in $\mathrm{CH}^2(\Omega_0)\cong(\mathbb Z/D_n\mathbb Z)H^2$, where $0\le N_1\le 2(p-1)$ and $0\le N_2\le(p-1)^2$ by \cite[Theorem~17.1, equation~(17.1)]{Goel26BoundedNorms} (as $h\ge r\ge 23\ge 3$). Since $p^2\le p^2+pN_1+N_2\le p^2+2p(p-1)+(p-1)^2=4p^2-4p+1$, divisibility by $pd_0$ forces $d_0\le\lfloor(4p^2-4p+1)/p\rfloor=4p-4$, contradicting $n\ge 8p-7$ ($d_0\ge 4p-3$).
\end{itemize}
This proves Part~(a); Part~(b) follows from \cite[Theorems~3.1 and~5.2]{Goel26BoundedNorms}.
\end{proof}

We now record the unified first-step ($E_{d+n}$) and second-step ($E_{d+2n}$) localized top-Chern obstructions on $J_0=Z(\Phi_1)_{\mathrm{red}}$ and settle general $A\ge 3$ and bipartite depth-$k$ segment annihilation.

For integers $t\ge 1$, $a_1\ge 1$, $a_2\ge 0$, $k\ge 1$, and odd prime $p$, define (with the convention $\binom{a+j-1}{j}=1$ for $j=0$ and $0$ for $a=0,j\ge 1$)
\[
  S_1(t,a_1,k,p):=\sum_{i=0}^{k}\binom{a_1+k-1-i}{k-i}\binom{t}{i}(p-1)^i,
\]
\[
  S_2(t,a_1,a_2,k,p):=\sum_{\substack{i,j_1,j_2\ge 0\\ i+j_1+j_2=k}}
    \binom{t}{i}(p-1)^i\binom{a_1+j_1-1}{j_1}p^{j_1}\binom{a_2+j_2-1}{j_2}.
\]

\begin{proposition}[First-step and second-step localized top-Chern obstructions]\label{step12:chern}
In the setting of Theorem~\ref{j0:alln3} ($\Phi_1:\mathcal O_{\Omega_2}^{\oplus a_2}\to\mathcal O_{\Omega_2}(p)^{\oplus a_1}$, $J_0=Z(\Phi_1)_{\mathrm{red}}$, taking $\Phi_1=0$ and $J_0=\Omega_2$ when $a_2=0$), assume $p\nmid d_0=(n+1)/2$.
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] \emph{(First step, $E_{d+n}$.)} Put $t_1:=t_{V_2,d+n}\ge 1$, assume $a_1+a_2\le t_1$, and set $k_1:=t_1-(a_1+a_2)+1\ge 1$. If $r-c-2s_2\ge 2(a_1a_2+k_1)+1$, then there is an integer $M^{(1)}$ with $1\le M^{(1)}\le S_1(t_1,a_1,k_1,p)$ such that $pd_0\mid p^{a_1a_2}M^{(1)}$ (so $d_0\le S_1(t_1,a_1,k_1,p)$); if $J_0=\Omega_2$ and $r-c-2s_2\ge 2k_1+1$, then $pd_0\mid M^{(1)}$ (so $d_0\le\lfloor S_1(t_1,a_1,k_1,p)/p\rfloor$).
\item[(b)] \emph{(Second step, $E_{d+2n}$.)} Put $t_2:=t_{V_2,d+2n}\ge 1$, assume $a_1+a_2\le t_2$, and set $k_2:=t_2-(a_1+a_2)+1\ge 1$. If $r-c-2s_2\ge 2(a_1a_2+k_2)+1$, then there is an integer $M^{(2)}$ with $p^{k_2}\le M^{(2)}\le S_2(t_2,a_1,a_2,k_2,p)$ such that $pd_0\mid p^{a_1a_2}M^{(2)}$ (so $d_0\le S_2(t_2,a_1,a_2,k_2,p)$); if $J_0=\Omega_2$ and $r-c-2s_2\ge 2k_2+1$, then $pd_0\mid M^{(2)}$ (so $d_0\le\lfloor S_2(t_2,a_1,a_2,k_2,p)/p\rfloor$).
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{Part (b).}
When $r-c-2s_2\ge 2(a_1a_2+k_2)+1>2a_1a_2+1$, Theorem~\ref{j0:alln3} gives $J_0\ne\emptyset$ (and when $J_0=\Omega_2$, $J_0$ is already nonempty since $r-c-s_2\ge 1$). Let $f:Y\to\mathbb P(V_2)_K$ be the reduced graph closure of $[u]\mapsto X(u)^{p-1}D'^{d+2n}_K\in\operatorname{Gr}(t_2,D'^{d+2n}_K)$ with tautological rank-$t_2$ subbundle $E_{d+2n}$, put $\Omega_Y=f^{-1}(\Omega_2)$ and $J_{0,Y}=f^{-1}(J_0)=Z(f^*\Phi_1)\subseteq\Omega_Y$. By reducedness of $Y$, $X(u)^{p-1}D'^{d+2n}_{\kappa(u)}\subseteq E_{d+2n,y_0}$ for every $y_0\in Y$ over $u=f(y_0)$. Combining this with Proposition~\ref{tower:step}(a) (for $a_2=0$) or Proposition~\ref{tower:step}(c) (for $a_2\ge 1$) on $S=J_0$ gives a fibrewise injective bundle map
\[
  \mathcal O_{(J_{0,Y})_{\mathrm{red}}}(p)^{\oplus a_1}\oplus\mathcal O_{(J_{0,Y})_{\mathrm{red}}}(1)^{\oplus a_2}
  \;\hookrightarrow\; E_{d+2n}|_{(J_{0,Y})_{\mathrm{red}}}.
\]
Dualizing yields $0\to\mathcal R\to E_{d+2n}^\vee\to\mathcal O(-p)^{\oplus a_1}\oplus\mathcal O(-1)^{\oplus a_2}\to 0$ on $(J_{0,Y})_{\mathrm{red}}$ with $\operatorname{rank}\mathcal R=k_2-1$, so $c(\mathcal R)=c(E_{d+2n}^\vee)(1-p\,f^*H)^{-a_1}(1-f^*H)^{-a_2}$ gives $\iota_Y^*(\alpha_{k_2})=c_{k_2}(\mathcal R)=0$ in $A^{k_2}((J_{0,Y})_{\mathrm{red}})$, where
\[
  \alpha_{k_2}:=\sum_{i+j_1+j_2=k_2}\binom{a_1+j_1-1}{j_1}p^{j_1}\binom{a_2+j_2-1}{j_2}c_i(E_{d+2n}^\vee)(f^*H)^{k_2-i}\in A^{k_2}(\Omega_Y).
\]
Capping $\iota_Y^*(\alpha_{k_2})=0$ with Fulton's localized top Chern class $\mathbb Z(f^*\Phi_1)\in\mathrm{CH}_{\dim Y-a_1a_2}((J_{0,Y})_{\mathrm{red}})$ (pushing forward to $p^{a_1a_2}(f^*H)^{a_1a_2}\cap[\Omega_Y]$; or directly $\alpha_{k_2}\cap[\Omega_Y]=0$ when $J_0=\Omega_2$) and pushing forward along $f$ via Chow localization yields $p^{a_1a_2}M^{(2)}H^{a_1a_2+k_2}=0$ in $\mathrm{CH}^{a_1a_2+k_2}(\Omega_2)$ (resp.\ $M^{(2)}H^{k_2}=0$ in $\mathrm{CH}^{k_2}(\Omega_2)$ when $J_0=\Omega_2$), where
\[
  M^{(2)}:=\sum_{i+j_1+j_2=k_2}\binom{a_1+j_1-1}{j_1}p^{j_1}\binom{a_2+j_2-1}{j_2}N_i,
  \qquad
  N_i:=\deg(f_*(c_i(E_{d+2n}^\vee)\cap[Y])).
\]
Since $e=h-s_2\ge r-s_2\ge 2k_2+1\ge k_2+1$ and $k_2\le t_2$, \cite[Theorem~17.1, equation~(17.1)]{Goel26BoundedNorms} gives $0\le N_i\le\binom{t_2}{i}(p-1)^i$ for $1\le i\le k_2$ ($N_0=1$), so $p^{k_2}\le\binom{a_1+k_2-1}{k_2}p^{k_2}\le M^{(2)}\le S_2(t_2,a_1,a_2,k_2,p)$. Applying \cite[Theorem~16.1]{Goel26BoundedNorms} concludes Part~(b).

\paragraph{Part (a).}
On $J_0$, Proposition~\ref{tower:step}(c) (or~(a) when $a_2=0$) embeds $t^{p-1}\mathcal P'^{d+n}\cong\mathcal O(1)^{\oplus a_1}\oplus\mathcal O^{\oplus a_2}$ fibrewise into $X(u)^{p-1}D'^{d+n}_{\kappa(u)}$, so replacing $E_{d+2n}$ by $E_{d+n}$ and $\mathcal O(p)^{\oplus a_1}\oplus\mathcal O(1)^{\oplus a_2}$ by $\mathcal O(1)^{\oplus a_1}\oplus\mathcal O^{\oplus a_2}$ yields the identical argument with $S_1(t_1,a_1,k_1,p)$ and $M^{(1)}\ge\binom{a_1+k_1-1}{k_1}\ge 1$.
\end{proof}

For integers $A\ge 3$ and $0\le m\le A-2$, define the $B$-independent polynomial-in-$p$ degree bounds (with zero Porteous constants: degree $m$ in $p$ for $D_{\mathrm{bip}}^{\mathrm{hier}}(A,m,p)$, and degree $A-1$ in $p$ for $D_{\mathrm{bip}}(A,p)$):
\[\begin{aligned}
  D_{\mathrm{bip}}(A,p):=\max\!\Biggl(&
    \frac{M(A,p)}{2},\;
    \max_{1\le a_1\le A}\left\lfloor\frac{S_2(A,a_1,0,A-a_1+1,p)}{p}\right\rfloor,\\
    &\max_{\substack{a_1,a_2\ge 1\\ a_1+a_2\le A}}S_2(A,a_1,a_2,A-a_1-a_2+1,p)
  \Biggr),
\end{aligned}\]
where $M(A,p)=2\max_{1\le k\le A}\binom{A}{k}p^{k-1}$, and for $1\le m\le A-2$:
\[\begin{aligned}
  D_{\mathrm{bip}}^{\mathrm{hier}}(A,m,p):=\max\!\Biggl(&
    2A-2,\;
    \max_{\substack{1\le a_1\le m\\ 1\le k\le m+1-a_1}}\max\bigl(S_1(A,a_1,k,p),\;\max_{1\le a_2\le A-a_1}S_2(A,a_1,a_2,k,p)\bigr),\\
    &\max_{\substack{1\le a_1\le m\\ 1\le k\le m+2-a_1}}\max\!\left(\left\lfloor\frac{S_1(A,a_1,k,p)}{p}\right\rfloor,\;\max_{0\le a_2\le A-a_1}\left\lfloor\frac{S_2(A,a_1,a_2,k,p)}{p}\right\rfloor\right)
  \Biggr),
\end{aligned}\]
with $D_{\mathrm{bip}}^{\mathrm{hier}}(A,0,p):=2A-2$.

\begin{theorem}[General bipartite Carlsson rank and hierarchical elimination]\label{bip:general}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ with $p\nmid d_0=(n+1)/2$, and let $3\le A\le B$ be integers.
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] \emph{(General bipartite elimination for arbitrary $Z\subseteq U$.)} Let $D'\subseteq(M,m_z)$ be any graded $kE$-equivariant direct summand with $A(D')\le A$ and $B(D')\le B$, and let $Z\subseteq U$ be any reduced irreducible closed subvariety of codimension $c\le B$. If $n>2D_{\mathrm{bip}}(A,p)=O_A(p^{A-1})$ is odd with $p\nmid d_0$ and $r-c\ge R_{\mathrm{bip}}(A,B)-B$, then $H^*(D'_K,m_y)=0$. Consequently, if $\min(\max_{j\text{ odd}}b_j,\max_{j\text{ even}}b_j)\le A$, $\max_j b_j\le B$, and $r\ge\max(R_{\mathrm{bip}}(A,B),h-3)$, then $\operatorname{codim}_U\mathcal Z\ge r$ and $\dim_k M\ge 2^h$.
\item[(b)] \emph{(Bipartite hierarchical codimension-deficit elimination.)} Assume $\min(\max_{j\text{ odd}}b_j,\max_{j\text{ even}}b_j)\le A$ and $\max_j b_j\le B$. For every $0\le m\le A-2$, if $n>2D_{\mathrm{bip}}^{\mathrm{hier}}(A,m,p)=O_A(p^m)$ is odd with $p\nmid d_0$ and $r\ge R_{\mathrm{bip}}(A,B)$, then $\mathcal Z$ has no irreducible component of codimension $A-m\le c<r$. Consequently, if $\operatorname{codim}_U\mathcal Z\ge A-m$ and $r\ge\max(R_{\mathrm{bip}}(A,B),h-3)$, then $\operatorname{codim}_U\mathcal Z\ge r$ and $\dim_k M\ge 2^h$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Suppose $H^*(D'_K,m_y)\ne 0$, and let $d$ be the least nonzero homology degree in a residue class modulo $n$ (replace $D'$ by that residue class). Note $r-c\ge\max(\lfloor(B+1)^2/4\rfloor+1,\,4A^2+2A+1+2\lfloor A^2/4\rfloor)$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{If $d$ lies in the $B$-parity:} Then $b_{d+n}(D')\le A$. Since $n>M(A,p)$, $r-c>\lfloor(B+1)^2/4\rfloor$, and $r-c\ge 7+2\lfloor(A-2)^2/4\rfloor=R(A)-A$ (as $4A^2+2A+1>7+2\lfloor(A-2)^2/4\rfloor$ for all $A\ge 3$), the proof of \cite[Theorem~18.1(b)]{Goel26BoundedNorms} (which uses only $b_{d+n}(D')\le A$, $r-c>\lfloor(B+1)^2/4\rfloor$ for \cite[Theorem~5.3]{Goel26BoundedNorms}, and $r-c\ge R(A)-A$) yields $n+1\le M(A,p)$, contradiction.

\item \emph{If $d$ lies in the $A$-parity:} Then $b_d(D')\le A$ and $b_{d+2n}(D')\le A$, so $1\le a_1\le A$, $0\le a_2\le 2A$, $s_2\le\lfloor A^2/4\rfloor+A^2$, $\beta_{\max}\le a_1+A$, and \eqref{bip:rc2s} gives $r-c-2s_2\ge 2A(A+1)+1\ge 2a_1(\beta_{\max}-a_1+1)+1$. By Theorem~\ref{j0:alln3}, $a_1+a_2=\beta_{\max}$ and $J_0=Z(\Phi_1)_{\mathrm{red}}\ne\emptyset$, so Proposition~\ref{tower:step}(a) (or~(c)) gives $a_1+a_2\le t_2:=t_{V_2,d+2n}\le A$. Put $k_2:=t_2-(a_1+a_2)+1\le A-(a_1+a_2)+1$. Because $a_1+a_2\le A$, we have $a_1a_2+k_2\le(a_1-1)(a_2-1)+A\le a_1(A-a_1)+1\le A(A+1)$, so $r-c-2s_2\ge 2(a_1a_2+k_2)+1$. If $a_2=0$, then $J_0=\Omega_2$, and Proposition~\ref{step12:chern}(b) gives $d_0\le\lfloor S_2(A,a_1,0,A-a_1+1,p)/p\rfloor\le D_{\mathrm{bip}}(A,p)$ (degree $\le A-1$ in $p$), contradiction. If $a_2\ge 1$, then $k_2\le A-a_1-a_2+1\le A-1$, and Proposition~\ref{step12:chern}(b) gives $d_0\le S_2(A,a_1,a_2,A-a_1-a_2+1,p)\le D_{\mathrm{bip}}(A,p)$ (degree $\le A-1$ in $p$), contradiction.
\end{itemize}
The Carlsson rank conclusion follows from \cite[Theorems~3.1 and~5.2]{Goel26BoundedNorms}.

\paragraph{Part (b).}
For $m=0$, $n>2(2A-2)$ is $n\ge 4A-3$, so this is Theorem~\ref{bip:linear}(b). Let $1\le m\le A-2$ and suppose $Z\subseteq\mathcal Z$ is an irreducible component of codimension $c$ with $A-m\le c<r$. Since $n\ge 4A-3$, Theorem~\ref{bip:linear} gives $2\le A-m\le c\le A-1$ and $1\le a_1\le A-c\le m$. By the proof of \cite[Lemma~11.1]{Goel26BoundedNorms}, $a_1+c-1\le\beta_{d+n}(u)\le a_1+a_2$ on $\Omega_2$, so $a_2\ge c-1\ge 1$. Because \eqref{bip:rc2s} holds (with $r-c-2s_2\ge 2a_1(\beta_{\max}-a_1+1)+1$ in both parities), Theorem~\ref{j0:alln3} gives $a_1+a_2=\beta_{\max}$ and $J_0=Z(\Phi_1)_{\mathrm{red}}\ne\emptyset$. Set $\iota=1$ and $t=t_{V_2,d+n}\le A$ if $d$ lies in the $B$-parity, or $\iota=2$ and $t=t_{V_2,d+2n}\le A$ if $d$ lies in the $A$-parity; in both cases $a_1+a_2\le t\le A$, and $a_1a_2+k\le A(A+1)$ for $k:=t-(a_1+a_2)+1$.
\begin{itemize}[leftmargin=1.5em]
\item If $a_2=c-1$, then $a_1+c-1\le\beta_{d+n}(u)\le a_1+a_2=a_1+c-1$ forces $J_0=\Omega_2$, and $k\le A-(a_1+A-m-1)+1=m+2-a_1$. Proposition~\ref{step12:chern} gives $d_0\le\lfloor S_\iota/p\rfloor\le D_{\mathrm{bip}}^{\mathrm{hier}}(A,m,p)$ (degree $\le k-1\le m+1-a_1\le m$ in $p$), contradiction.
\item If $a_2\ge c$, then $k\le A-(a_1+A-m)+1=m+1-a_1\le m$, and Proposition~\ref{step12:chern} gives $d_0\le S_\iota\le D_{\mathrm{bip}}^{\mathrm{hier}}(A,m,p)$ (degree $\le k\le m$ in $p$), contradiction.
\end{itemize}
Thus no component of codimension $A-m\le c<r$ exists; \cite[Theorem~3.1]{Goel26BoundedNorms} gives $\dim_k M\ge 2^h$.
\end{proof}

Because Theorems~\ref{bip:A1}(a), \ref{bip:A2}(a), and~\ref{bip:general}(a) apply to any irreducible $Z\subseteq U$ of codimension $c\le B$ (not only components of $\mathcal Z$), the depth-$k$ exactness argument of \cite[Theorem~19.1]{Goel26BoundedNorms} carries over verbatim with $B$-independent degree thresholds.

\begin{corollary}[Bipartite depth-$k$ jump and segment annihilation]\label{bip:depthk}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$, let $1\le A\le B$, and assume one of the following:
\begin{itemize}[leftmargin=1.5em]
\item $A=1$, $n\ge 3$ odd with $n\ne 2p-1$ (no $p\nmid d_0$), and $R_0:=B+\max(\lfloor(B+1)^2/4\rfloor+1,6)$;
\item $A=2$, $n\ge 8p-7$ odd with $p\nmid d_0$, and $R_0:=B+\max(\lfloor(B+1)^2/4\rfloor+1,23)$;
\item $A\ge 3$, $n>2D_{\mathrm{bip}}(A,p)$ odd with $p\nmid d_0$, and $R_0:=R_{\mathrm{bip}}(A,B)$.
\end{itemize}
Let $D_\alpha$ be any individual $U$-connected segment of $M$ (supported in degrees $d_0',d_0'+n,\ldots,D_0'$) satisfying $A(D_\alpha)\le A$ and $B(D_\alpha)\le B$. If $r\ge R_0$, then:
\begin{enumerate}[leftmargin=1.8em]
\item[(a)] $b_{d_0'+jn}(D_\alpha)=b_{D_0'-jn}(D_\alpha)=0$ for every $0\le j\le r-B-1$;
\item[(b)] if $\operatorname{length}(D_\alpha)\le 2(r-B)+1$, then $I^{p-1}D_\alpha=0$ (and if $\operatorname{length}(D_\alpha)\le r$, then $D_\alpha=0$).
\end{enumerate}
\end{corollary}

\begin{proof}
Suppose $b_{d_0'}(D_\alpha)=\cdots=b_{d_0'+(k-1)n}(D_\alpha)=0$ and $b_{d_0'+kn}(D_\alpha)\ge 1$ for some $0\le k\le r-B-1$. Pick $u_0\in k^h$ and a nonzero $v_0\in X(u_0)^{p-1}D_\alpha^{d_0'+kn}$, and put $W:=\{z\in U:m_z(v_0)=0\}$, a linear subspace of codimension $c\le b_{d_0'+(k+1)n}(D_\alpha)\le B$. Since $r-c\ge r-B\ge k+1$, \cite[Proposition~13.1]{Goel26BoundedNorms} (as in the proof of \cite[Theorem~19.1(a)]{Goel26BoundedNorms}) shows that $[v_0]\ne 0$ in $H^{d_0'+kn}(D_\alpha\otimes k(W),m_y)$. Yet $r-c\ge R_0-B$, so Theorems~\ref{bip:A1}(a), \ref{bip:A2}(a), or~\ref{bip:general}(a) forces $H^*(D_\alpha\otimes k(W),m_y)=0$, a contradiction. Inducting on $k=0,\ldots,r-B-1$ and applying duality (\cite[Remark~4.2]{Goel26BoundedNorms}) proves Part~(a). For Part~(b), if $\operatorname{length}(D_\alpha)=2(r-B)+1$, the middle degree $d_0'+(r-B)n$ has both neighbors with $b=0$; if $b_{d_0'+(r-B)n}(D_\alpha)\ge 1$, taking $W=U$ ($c=0$) and applying \cite[Proposition~13.1]{Goel26BoundedNorms} (as $r\ge r-B+1$ since $B\ge 1$) produces a nonzero class in $H^{d_0'+(r-B)n}(D_\alpha\otimes k(U),m_y)$, contradicting \cite[Theorem~5.3]{Goel26BoundedNorms} (exactly as in \cite[Theorem~19.1(b)]{Goel26BoundedNorms}). Hence $b_j(D_\alpha)=0$ for all $j$, giving $I^{p-1}D_\alpha=0$ by polarization; since $r\ge R_0\ge 2B$ implies $r\le 2(r-B)+1$, $\operatorname{length}(D_\alpha)\le r$ yields $I^{p-1}D_\alpha=0$, $\operatorname{codim}_U\mathcal Z(D_\alpha)\ge r$, and hence $D_\alpha=0$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}

\bibitem{Car}
G.~Carlsson,
\emph{Free $(\mathbb Z/2)^k$-actions and a problem in commutative algebra},
in \emph{Transformation Groups, Pozna\'n 1985},
Lecture Notes in Math.~1217, Springer, Berlin, 1986, pp.~79--83.

\bibitem{Fulton}
W.~Fulton,
\emph{Intersection Theory}, 2nd~ed., Springer, Berlin, 1998.

\bibitem{Goel26ABI}
D.~Goel,
\emph{The Avramov--Buchweitz--Iyengar (2007) Rank Conjecture Holds in Characteristic 2, Even over Singular Local Rings}, 2026,
\href{https://doi.org/10.5281/zenodo.25771706}{doi:10.5281/zenodo.25771706}

\bibitem{Goel26OddP}
D.~Goel,
\emph{Carlsson's Rank Conjecture Holds at Odd Primes Under Transgression, Cohomology Generation, or Cyclic Norm Criteria}, 2026,
\href{https://doi.org/10.5281/zenodo.25778054}{doi:10.5281/zenodo.25778054}

\bibitem{Goel26BoundedNorms}
D.~Goel,
\emph{Higher-Codimension Chow Obstructions Settle Arbitrary-Block Cases of Carlsson's (1986) Rank Conjecture}, 2026,
\href{https://doi.org/10.5281/zenodo.25821280}{doi:10.5281/zenodo.25821280}

\bibitem{Goel26PolyDeg}
D.~Goel,
\emph{Carlsson's (1986) Rank Conjecture Holds in Polynomial-Degree Bounded-Norm Cases}, 2026,
\href{https://doi.org/10.5281/zenodo.25835152}{doi:10.5281/zenodo.25835152}

\bibitem{Hal}
S.~Halperin,
\emph{Rational homotopy and torus actions},
in \emph{Aspects of Topology}, London Math.\ Soc.\ Lecture Note Ser.~93,
Cambridge Univ.\ Press, Cambridge, 1985, pp.~293--306.

\bibitem{IW}
S.~B.~Iyengar and M.~E.~Walker,
\emph{Examples of finite free complexes of small rank and small homology},
Acta Math.\ \textbf{221} (2018), 143--158.

\bibitem{PW4}
Q.~Peng and P.~Wu,
\emph{The mod-$p$ toral rank conjecture and Carlsson's conjecture in rank four},
version~3.1.0, 13~December~2026,
\href{https://doi.org/10.5281/zenodo.25141815}{doi:10.5281/zenodo.25141815}

\bibitem{PW5}
Q.~Peng and P.~Wu,
\emph{The mod-$p$ toral rank conjecture and Carlsson's conjecture in rank five with Poincar\'e duality},
version~6.1.0, 14~December~2026.

\bibitem{RS}
H.~R\"uping and M.~Stephan,
\emph{Multiplicativity and nonrealizable equivariant chain complexes},
Algebr.\ Geom.\ Topol.\ \textbf{22} (2022), 2059--2097.

\bibitem{Chow}
The Stacks Project Authors,
\emph{Chow Homology and Chern Classes},
Stacks Project, Tag~02RX.

\bibitem{VB}
K.~VandeBogert,
\emph{Carlsson's conjecture and the generalized total rank conjecture in characteristic~$2$},
arXiv:2607.22844v3 (2026).

\end{thebibliography}
\end{document}